\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage[letterpaper,margin=1.12in]{geometry}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\g}{\mathfrak g}
\newcommand{\cC}{\mathcal C}

\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\id}{\operatorname{id}}

\newcommand{\chq}{\chi_q}
\newcommand{\chqm}{\chi_q^-}
\newcommand{\bb}{\widetilde B}
\newcommand{\yp}{\widehat y}
\newcommand{\D}{\operatorname{D}}

\newcommand{\pp}[1]{[#1]_+}
\newcommand{\Kh}{K^b}
\newcommand{\inj}{\mathrm{inj}}
\hypersetup{
 pdftitle={On the Hernandez-Leclerc formula},
 pdfauthor={},
 pdfsubject={The geometric q-character formula for real simple quantum loop representations}
}
\makeatletter
\def\@settitle{\begin{center}%
  \baselineskip16\p@\relax\normalfont\large\bfseries\@title
  \end{center}}
\def\section{\@startsection{section}{1}%
  \z@{.7\linespacing\@plus\linespacing}{.5\linespacing}%
  {\normalfont\bfseries\centering}}
\makeatother
\title[The Hernandez--Leclerc formula]{On the Hernandez--Leclerc formula}
\date{November 25, 2026}

\begin{document}
\begin{abstract}
We prove the Hernandez--Leclerc geometric \(q\)-character formula
for every real simple module in \(\mathcal C^-\), in all finite
Dynkin types and at every \(q\in\mathbb C^\times\) that is not a
root of unity. The coefficients are ordinary Euler characteristics
of quiver Grassmannians of the prescribed generic injective kernel.
\end{abstract}
\maketitle

\section{Introduction}

Let \(\g\) be a finite-dimensional complex simple Lie algebra, with
simple-root index set \(I\), and let \(q\in\C^\times\) be not a root
of unity. We consider finite-dimensional type \(1\) modules over the
untwisted quantum loop algebra \(U_q(L\g)\). Drinfeld's current
realization \cite{Drinfeld} supplies the currents defining highest \(\ell\)-weights,
and Chari and Pressley \cite[Theorem 3.3]{CP} classify the simple
modules by tuples of Drinfeld polynomials. Their spectral parameters
are encoded by formal variables \(Y_{i,a}\), where \(i\in I\) and
\(a\in\C^\times\). A finite product of these variables with
nonnegative exponents is a \emph{dominant monomial}; we denote by
\(L(m)\) the simple module with highest monomial \(m\).

The \(q\)-character introduced by Frenkel and Reshetikhin
\cite{FR} records the dimensions of the simultaneous generalized
\(\ell\)-weight spaces as coefficients of Laurent monomials in the
\(Y_{i,a}\). It defines an injective ring homomorphism from the
Grothendieck ring, whose multiplication comes from tensor product,
to a Laurent polynomial ring \cite[Theorem 3]{FR}. Thus it retains
the spectral information in addition to the ordinary weight
multiplicities. Frenkel and Mukhin \cite{FM} developed the
combinatorics of these characters through simple-root monomials
and screening operators. In particular, the lower monomials of
\(\chq L(m)\) are expressed as \(m\) times products of inverse
simple-root monomials. Computing their coefficients is the
character problem considered here.

In simply laced type, Nakajima \cite{Nak01} constructed
finite-dimensional quantum affine representations from quiver
varieties. The geometry describes standard modules and the
intersection-cohomology multiplicities which determine their simple
constituents. His \(t\)-analogs of \(q\)-characters refine these
multiplicities and give a bar-invariant triangular basis whose
specialization at \(t=1\) is the simple-character basis
\cite[Theorem 8.1]{Nak04}. Hernandez \cite{Hernandez04} developed an
algebraic theory of \((q,t)\)-characters for general finite type
and formulated the corresponding canonical-specialization
conjecture. This question concerns the identification of a
deformed basis with the characters of actual simple modules.

A second geometric character construction arose from cluster
algebras. Fomin and Zelevinsky \cite{FZ} introduced these algebras
by iterated exchange relations. Caldero and Chapoton \cite{CC}
expressed cluster variables through Euler characteristics of quiver
Grassmannians. For a representation \(M\), these are varieties of
subrepresentations with a fixed dimension vector. Derksen, Weyman
and Zelevinsky \cite{DWZ1,DWZ2} extended representation mutation to
quivers with potentials and established mutation formulas for
the associated \(F\)-polynomials, degrees and \(E\)-invariants.
These formulas provide the representation-theoretic counterpart
of seed mutation that will be used below.

A simple module \(L\) is \emph{real} if \(L\otimes L\) is simple.
The distinction between real and imaginary basis elements was
developed by Leclerc \cite{Leclerc} in the study of multiplication
in the dual canonical basis. Hernandez and Leclerc \cite{HL10}
introduced finite spectral categories and proposed their monoidal
categorification by cluster algebras. A cluster monomial is a
product, with nonnegative exponents, of variables belonging to one
seed. Their program relates these monomials to real simple modules.
At level one, Hernandez and Leclerc proved the correspondence in
types \(A_n\) and \(D_4\), and Nakajima extended it to all ADE types
\cite{HL10,Nakajima}. Hernandez's tensor-product theorem
\cite{Hernandez10} also implies that every positive tensor power
of a real simple module is simple.

In \cite{HL}, Hernandez and Leclerc passed to the category
\(\cC^-\). Its simple constituents have highest monomials in one
fixed integral spectral component, with labels \(Y_{i,q^s}\) for
\(s\le0\). Their cluster algorithm computes the characters of
Kirillov--Reshetikhin modules in every finite Dynkin type
\cite[Theorem 3.1]{HL}; their Theorem 4.8 gives a geometric formula
for those modules. The proposed extension to all real simples is
Conjecture 5.3 of that paper. To state it, let \(\chqm\) delete
from a \(q\)-character every monomial containing a variable with
positive spectral label. The exponents of \(m\) in the initial
Kirillov--Reshetikhin monomials prescribe two injective modules;
\(K(m)\) is the kernel of a generic map from the negative part
to the positive part. Let \(\chi\) denote ordinary topological
Euler characteristic and \(\Gr_eK(m)\) the variety of
subrepresentations with dimension vector \(e\). With the
simple-root monomials \(A_{i,p}\) of \eqref{eq:root}, the conjecture
is
\begin{equation}\label{eq:intro}
 \chqm(L(m))
 =m\sum_e\chi\bigl(\Gr_e K(m)\bigr)
       \prod_{(i,p)}A_{i,p}^{-e_{i,p}}
\end{equation}
for every real simple \(L(m)\in\cC^-\). The vertices \((i,p)\),
the injective multiplicities and the boundary convention are
specified in Section~\ref{sec:notation}. The neighboring
Conjecture 5.2 of \cite{HL} concerns the correspondence between
real simple modules and cluster monomials.

Several families beyond the original Kirillov--Reshetikhin modules
have been treated. Duan and Schiffler \cite{DS20} proved the
generic-kernel formula for prime snake modules of types \(A\)
and \(B\). Guo, Duan and Luo \cite{GDL} obtained formulas for
type-\(A\) Hernandez--Leclerc modules, and Tong, Duan and Luo
\cite{TDL} treated minimal affinizations of type \(G_2\).
More generally, Cao, Fujita and Murakami
\cite[Theorems 1.10 and 6.34]{CFM} give an ordinary-Euler geometric
\(q\)-character formula for every \emph{reachable} simple, meaning
one represented by a cluster monomial reached from the prescribed
initial seed. Their Grassmannian module corresponds to the
degree-zero cohomology of a rigid two-term injective complex
under the identification with graded modules over a generalized
preprojective algebra.

Finite spectral windows provide a setting for comparing these
constructions. Duan and Schiffler \cite{DS26} formulated
real-simple and geometric-character conjectures for simply laced
height categories; the sink--source, infinite-level specialization
recovers \eqref{eq:intro}. Qin \cite{Qin} constructed common
triangular bases compatible with mutation and proved monoidal
categorification results for simply laced quantum affine
categories. Fujita, Hernandez, Oh and Oya
\cite{FHOO22,FHOO} constructed isomorphisms among quantum
Grothendieck rings and their cluster structures. Their finite-word
construction retains the frozen variables, which record the ends
of the spectral windows. The compatibility of these isomorphisms
with canonical bases permits the transfer of complete degree
labels between different types.

The canonical-specialization theorem is known in ADE from
\cite{Nak04}, in type \(B\) from \cite{FHOO22}, and in all
classical types from Fujita and Qin \cite[Theorem 2.13]{FQ}.
Tang \cite[Theorem 1.1]{Tang} proves it in every finite Dynkin
type and at every non-root-of-unity \(q\in\C^\times\). Consequently
the canonical-basis isomorphisms of \cite{FHOO} specialize to
isomorphisms preserving actual simple classes and their tensor
product multiplicities. Appendix~\ref{app:g2} supplies the
corrected Laurent calculation for the \(G_2\) generation argument
in \cite[Proposition 12.2]{Tang}.

The other immediate input is Juan's finite ADE realization theorem
\cite[Theorem 3.13, Proposition 6.6 and Corollary 6.7]{Juan}.
It assigns to every real simple in a finite ADE window a two-term
presilting object, together with its decorated representation and
its generic injective-kernel formula. Frozen tensor factors are
included. The resulting self \(E\)-invariant vanishes, and its
character coefficients are ordinary Euler characteristics.
Section~\ref{sec:inputs} states the precise input;
Appendix~\ref{app:euler} gives the coefficient specialization
and the finite-kernel comparison.

Recent related results concern reachability and open orbits.
Smith \cite{SmithReach} proves reachability in finite ADE windows
when each component of the high-defect subquiver is mutation-acyclic
or has a dense cluster \(g\)-vector fan. He also proves reachability
under a prehomogeneous separator condition on
Poincar\'e--Birkhoff--Witt parameters.
His open-orbit
result \cite{SmithOrbit} identifies specialized dual canonical
and dual semicanonical elements on open-orbit components for
symmetric Cartan data. The orbit considered in the following
theorem lies in the Hom-space of the injective presentation
fixed by the original highest monomial.

\begin{theorem}\label{thm:main}
Let \(\g\) have any finite Dynkin type and let \(q\in\C^\times\) be
not a root of unity. For every real simple \(L(m)\in\cC^-\), the
space of homomorphisms between the two injective modules prescribed
by \(m\) has a unique dense open change-of-basis orbit. Its kernel
\(K(m)\) is finite-dimensional and satisfies \eqref{eq:intro}, with
all the conventions of Hernandez--Leclerc \cite[Conjecture 5.3]{HL}.
\end{theorem}

The proof transports a real simple to a
finite ADE window, applies the realization theorem, and mutates
the resulting decorated representation back while retaining every
frozen degree coordinate. Full column rank of the extended
exchange matrix then recovers the degree prescribed by \(m\).
The vanishing self \(E\)-invariant identifies the source and target
injectives and gives an open orbit of differentials.

We then lower the finite-window boundary while keeping the upper
boundary fixed. A bound on original path lengths stabilizes the
relevant Hom and End spaces. The coefficient of the full dimension
vector in a quiver-Grassmannian polynomial is one, so a fixed
\(F\)-polynomial forces the increasing finite kernels to stabilize
as submodules. This identifies their limit with the original
\(K(m)\). Sections~\ref{sec:windows}--\ref{sec:proof} give these
steps, and the parameter comparison in Section~\ref{sec:inputs}
extends the formula to every non-root-of-unity complex \(q\).

\section{The original quiver and the prescribed kernel}\label{sec:notation}

\subsection{Vertices and spectral labels}

Throughout, \(\N=\{0,1,2,\ldots\}\), \([b]_+=\max(b,0)\),
and \(\delta_{ij}\) is the Kronecker delta.
Let \(C=(c_{ij})_{i,j\in I}\) be the Cartan matrix of \(\g\). Choose
positive integers \(d_i\), with \(\min_i d_i=1\), such that
\(B=DC=(b_{ij})\) is symmetric, where \(D=\operatorname{diag}(d_i)\).
Write \(r=\max_i d_i\); thus \(r\in\{1,2,3\}\).
We write \(i\sim j\) when \(i,j\) are adjacent in the Dynkin diagram,
and put \(q_i=q^{d_i}\). All quantum-loop modules considered here
are finite-dimensional and of type \(1\): the Cartan generators
act semisimply with eigenvalues in \(q_i^\Z\).

Let \(Y_{i,a}\), \(i\in I\), \(a\in\C^\times\), be independent
formal variables encoding the fundamental highest \(\ell\)-weights.
A monomial is \emph{dominant} if its exponents are nonnegative.
All monomials have finite support. The highest-\(\ell\)-weight
classification assigns a unique simple module \(L(m)\) to each
dominant monomial \(m\) \cite[Theorem 3.3]{CP}. For a module \(M\),
write \(M_\mu\) for its simultaneous generalized Cartan-current
eigenspace with \(\ell\)-weight monomial \(\mu\). Its \(q\)-character is
\[
 \chq(M)=\sum_\mu\dim_\C(M_\mu)\,\mu.
\]
For a tensor subcategory \(\cC\) closed under subquotients, its
Grothendieck ring \(K_0(\cC)\) is generated by module classes with
the relations from short exact sequences; multiplication is
\([M][N]=[M\otimes N]\). Its additive basis consists of the simple
classes. The \(q\)-character is an injective ring homomorphism
\cite[Theorem 3]{FR}.

Consider the quiver on \(I\times\Z\) with arrows
\[
 (i,p)\longrightarrow(j,p+b_{ij})
 \qquad\text{whenever }b_{ij}\ne0.
\]
It has two isomorphic connected components \cite[Lemma 2.2]{HL}.
Fix one, with vertex
set \(V\), and put
\begin{equation}\label{eq:vertex-sets}
 \begin{gathered}
 W=\{(i,p+d_i):(i,p)\in V\},\qquad
 W^-=\{(i,s)\in W:s\le0\},\\
 V^-=\{(i,p)\in V:p+d_i\le0\}.
 \end{gathered}
\end{equation}
The full subquiver on \(V^-\) is denoted by \(\Gamma^-\).
Its arrow set is \(\Gamma^-_1\). We denote the length-zero path
at a vertex \(v\) by \(e_v\) and compose paths from right to left:
\(\beta\alpha\) traverses \(\alpha\) first.
Its vertices are potential vertices. The corresponding spectral
vertex is \((i,p+d_i)\). In particular, the upper boundary is
\(p+d_i\le0\).

We write \(Y_{i,s}=Y_{i,q^s}\). For \((i,p)\in V\), set
\begin{equation}\label{eq:root}
 A_{i,p}
 =Y_{i,p-d_i}Y_{i,p+d_i}
   \prod_{j\ne i}\ \prod_{k=1}^{-c_{ji}}
         Y_{j,p-c_{ji}+1-2k}^{-1}.
\end{equation}
An empty product is \(1\). This is precisely the root convention
of \cite[(6), (15)]{HL}.

The root monomials are algebraically independent. To see this,
note that \(-c_{ji}\le d_i\) on every finite-type edge. Thus each
neighboring label in \(A_{i,p}\) is at most
\(p-c_{ji}-1<p+d_i\); its unique variable at the largest label is
\(Y_{i,p+d_i}\), with exponent one. In a nontrivial finite
multiplicative relation \(\prod A_{i,p}^{n_{i,p}}=1\), choose the
largest \(H=p+d_i\) with \(n_{i,p}\ne0\). The exponent of
\(Y_{i,H}\) is exactly \(n_{i,H-d_i}\), so one of these exponents
is nonzero, a contradiction. Distinct polynomial monomials in the
\(A_{i,p}\) therefore remain distinct Laurent monomials in the
\(Y\)-variables, which also proves algebraic independence.

The category \(\cC^-\) consists of representations whose simple
constituents have dominant highest monomials in the variables
\(Y_{i,s}\), \((i,s)\in W^-\). The truncation \(\chqm\) deletes from
\(\chq\) every monomial containing a variable \(Y_{i,s}\) with
\(s>0\) to a nonzero power. It is an injective ring homomorphism
on \(K_0(\cC^-)\), by \cite[Proposition 3.10]{HL}.

\subsection{The potential}

For each adjacent ordered pair \(i,j\), consider every cycle
contained in \(\Gamma^-\) of the form
\[
 (i,p)\longrightarrow(j,p+b_{ij})
 \longrightarrow(i,p+2b_{ij})
 \longrightarrow(i,p+2b_{ij}+2d_i)
 \longrightarrow\cdots\longrightarrow(i,p).
\]
There are \(-c_{ij}\) vertical arrows and two oblique arrows.
Let \(S^-\) be the sum of these cycles, each taken once up to cyclic
permutation. For a cycle \(a_n\cdots a_1\), its cyclic derivative is
\[
 \partial_a(a_n\cdots a_1)
 =\sum_{k:\,a_k=a}a_{k-1}\cdots a_1a_n\cdots a_{k+1}.
\]
Every arrow occurs in only finitely many summands of \(S^-\).
Consequently all cyclic derivatives are finite sums of paths, and
the ordinary path-algebra quotient
\begin{equation}\label{eq:half-algebra}
 A^-=\C\Gamma^-/(\partial_aS^-:a\in\Gamma^-_1)
\end{equation}
is defined. This is the algebra of \cite[Definition 4.1]{HL}.
We regard its modules as quiver representations; an arrow from
\(u\) to \(v\) acts from the space at \(u\) to the space at \(v\).

Let \(I_v\) be the injective representation with simple socle at
\(v\). In these conventions its space at \(u\) is the dual of the
space of paths from \(u\) to \(v\), modulo the relations. It satisfies
\begin{equation}\label{eq:injective-adjunction}
 \Hom_{A^-}(N,I_v)\simeq\D N_v,\qquad
 \D=\Hom_\C(-,\C).
\end{equation}
The path estimates in Section~\ref{sec:stability} will in particular
show that the fixed path spaces needed here are finite-dimensional.

\subsection{The degree and the two injective terms}

For \((i,s)\in W^-\), define
\begin{equation}\label{eq:z}
 z_{i,s}=\prod_{\substack{k\ge0\\s+2kd_i\le0}}Y_{i,s+2kd_i}.
\end{equation}
Set \(z_{i,t}=1\) for \(t>0\). Then
\(Y_{i,s}=z_{i,s}/z_{i,s+2d_i}\). If
\[
 m=\prod_{(i,s)\in W^-}Y_{i,s}^{u_{i,s}},
 \qquad u_{i,s}\in\N,
\]
with finite support, extend \(u\) by zero and put
\begin{equation}\label{eq:original-g}
 g_{i,s}=u_{i,s}-u_{i,s-2d_i}
 \quad((i,s)\in W^-),\qquad
 m=\prod_{(i,s)\in W^-}z_{i,s}^{g_{i,s}}.
\end{equation}
Only coordinates in \(W^-\) occur in this expression. The prescribed
injectives are
\begin{equation}\label{eq:prescribed-injectives}
 I(m)^-=\bigoplus_{(i,s)\in W^-}
      I_{i,s-d_i}^{\pp{-g_{i,s}}},
 \qquad
 I(m)^+=\bigoplus_{(i,s)\in W^-}
      I_{i,s-d_i}^{\pp{g_{i,s}}}.
\end{equation}
The sign convention is that a generic map goes from \(I(m)^-\)
to \(I(m)^+\).

For a finite-dimensional representation \(M\), its ordinary
\(F\)-polynomial is
\begin{equation}\label{eq:F}
 F_M(y)=\sum_{e\in\N^{(V^-)}}\chi(\Gr_eM)y^e,\qquad
 y^e=\prod_{v\in V^-}y_v^{e_v}.
\end{equation}
Here \(\Gr_eM\) is the projective variety of subrepresentations of
dimension vector \(e\), and \(\N^{(V^-)}\) denotes finitely
supported nonnegative vectors. Only finitely many \(e\) occur. In particular,
\(F_M(0)=1\). All Euler characteristics in this paper are the ordinary
ones; for these projective varieties they also equal Euler
characteristics with compact support.

Hernandez--Leclerc define \(K(m)\) as the kernel of a generic map in
\(\Hom_{A^-}(I(m)^-,I(m)^+)\). Their genericity means a dense open set
on which the finite kernel has constant \(F\)-polynomial. We prove
the stronger statement that, for a real simple, this affine space
has a unique dense open orbit. Thus its generic kernel has a
well-defined isomorphism class.

\begin{example}\label{ex:A1}
In type \(A_1\), choose the branch with even spectral labels. For
\(m=Y_s\), \(s\le-2\), one has \(I(m)^-=I_{s+1}\) and
\(I(m)^+=I_{s-1}\). The vertical quiver has arrows \(p\to p+2\);
the generic map is the natural surjection, and its kernel is
one-dimensional at \(s+1\). Consequently
\[
 mF_{K(m)}(A^{-1})
 =Y_s(1+A_{s+1}^{-1})
 =Y_s+Y_{s+2}^{-1}.
\]
For \(s=0\), the negative degree at \(s+2\) is outside \(W^-\);
then \(I(m)^-=0\), \(K(m)=0\), and the truncated character is \(Y_0\).
This also illustrates the vertex shift in
\eqref{eq:prescribed-injectives}.
\end{example}

\section{Parameters and representation-theoretic inputs}\label{sec:inputs}

\subsection{Formal and complex parameters}

The \emph{integral spectral category} \(\cC_\Z(q)\) is the full
Serre tensor category whose simple constituents have highest
monomials in \(Y_{i,q^s}\), \(i\in I\), \(s\in\Z\).
The finite-seed results used below are formulated over
\(\overline{\Q(q)}\). We compare their integral spectral categories
with those at complex parameters.

\begin{lemma}\label{lem:base-change}
Choose \(q_0\in\C^\times\) transcendental over \(\Q\). The embedding
\(\Q(q)\to\C\), \(q\mapsto q_0\), extends to
\(k=\overline{\Q(q)}\). Extension of scalars identifies the simple
bases, tensor-product composition multiplicities, and
\(q\)-character coefficients of the integral spectral categories over
\(k\) and at \(q_0\). It preserves every finite spectral window
and the property of being real.
\end{lemma}

\begin{proof}
The extension of the field embedding exists because \(\C\) is
algebraically closed. Let \(M\) be a finite-dimensional simple
module over \(k\). Its action image \(R\subseteq\End_k(M)\) is a
finite-dimensional algebra acting faithfully and irreducibly.
Its radical annihilates \(M\), hence is zero. The
Artin--Wedderburn decomposition of \(R\), together with the
faithfulness and simplicity of \(M\), consists of a single full
matrix algebra over \(k\). Thus \(R=\End_k(M)\). After extending
scalars its image is still the full matrix algebra, so
\(\C\otimes_kM\) is simple.

The highest \(\ell\)-weight classification, recalled in
\cite[\S2.3]{HL}, labels these simples by
dominant monomials. Extension of scalars sends \(Y_{i,q^s}\) to
\(Y_{i,q_0^s}\). Every complex simple with one of these labels is
the scalar extension of the formal simple with that label, by
uniqueness in the classification. Distinct labels remain distinct.
Extending a composition series is exact and keeps all its factors
simple, so all composition multiplicities, including those of
tensor products, are unchanged.

The Cartan currents on a fixed finite-dimensional module generate
a finite-dimensional commutative action algebra. Since \(k\) is
algebraically closed, its simultaneous generalized eigenspaces
remain the same spaces after scalar extension. Their dimensions
and distinct eigencharacters are preserved. This proves the
assertion for \(q\)-characters. The window condition is a condition
on the highest labels, and reality is the condition that the square
of a simple class is a single simple class.
\end{proof}

\begin{lemma}\label{lem:q-independence}
Let \(q,q'\in\C^\times\) be not roots of unity. There is an
isomorphism of based Grothendieck rings
\[
 K_0(\cC_\Z(q))\longrightarrow K_0(\cC_\Z(q'))
\]
which sends \([L(\prod Y_{i,q^s}^{u_{i,s}})]\) to
\([L(\prod Y_{i,(q')^s}^{u_{i,s}})]\) and preserves every
\(q\)-character coefficient. It preserves reality and the original
truncation.
\end{lemma}

\begin{proof}
Write \(q=\exp(\pi\sqrt{-1}\,\hbar)\). Since \(q\) is not a root of
unity, \(\hbar\notin\Q\). The set
\[
 \Pi_\hbar=\frac{\hbar}{2}\Z
\]
satisfies
\((\Pi_\hbar-\Pi_\hbar)\cap\Z=\{0\}\) and
\(\Pi_\hbar\pm\hbar/2=\Pi_\hbar\). Its exponential image is
\(q^\Z\). The theorem of Gautam--Toledano Laredo in
\cite[\S6.3]{GTL} therefore gives the exact equivalence between
the corresponding Yangian and quantum-loop spectral categories.
Write \(X_{i,a}\) for the additive highest-weight variable of a
Yangian Drinfeld root \(a\). The proposition in \cite[\S7.7]{GTL}
gives the \(q\)-character diagram, with
\[
 X_{i,a}\longmapsto Y^{\mathrm{raw}}_{i,\exp(2\pi\sqrt{-1}\,a)},
\]
and explicitly identifies the induced map as an isomorphism of
commutative Grothendieck rings.

Let \(Y_\hbar(\g)\) denote the Yangian in the current presentation
of \cite[\S2.2]{GTL}, with modes \(x^\pm_{i,n},\xi_{i,n}\),
\(n\in\N\), and degree-zero Cartan generators.
Its Cartan current is
\[
 \xi_i^{(\hbar)}(u)=1+\hbar\sum_{n\ge0}\xi_{i,n}u^{-n-1}.
\]
There is an algebra isomorphism fixing the Cartan generators,
\[
 Y_\hbar(\g)\longrightarrow Y_1(\g),\qquad
 x^\pm_{i,n}\longmapsto\hbar^n x^\pm_{i,n},\qquad
 \xi_{i,n}\longmapsto\hbar^n\xi_{i,n}.
\]
For nonnegative integers \(a,b\), the defining relation
\begin{align*}
 [\xi_{i,a+1},x^\pm_{j,b}]-[\xi_{i,a},x^\pm_{j,b+1}]
 ={}&\pm\frac{\hbar d_i c_{ij}}2
       (\xi_{i,a}x^\pm_{j,b}+x^\pm_{j,b}\xi_{i,a})
\end{align*}
acquires the factor \(\hbar^{a+b+1}\) on both sides. The
root-current relation with \(x^\pm_{i,a}\) in place of
\(\xi_{i,a}\) has the same factor. The relation
\[
 [x^+_{i,a},x^-_{j,b}]=\delta_{ij}\xi_{i,a+b}
\]
acquires \(\hbar^{a+b}\). Each Serre relation has the common
factor \(\hbar^{a_1+\cdots+a_{1-c_{ij}}+b}\), and the Cartan
relations are homogeneous with the Cartan generators in degree zero.
These are all families of defining relations. Since \(\hbar\ne0\),
the inverse scales the mode of index \(n\) by \(\hbar^{-n}\).
The displayed current is sent to \(\xi_i^{(1)}(u/\hbar)\).
Pullback thus sends a
Yangian spectral root \(a\) to \(\hbar a\).
All the integral quantum-loop categories consequently have the
same Yangian model, with roots in \(\frac12\Z\).

The superscript \(\mathrm{raw}\) records the
polynomial-root convention in \cite[\S7]{GTL}. The factor
\[
 q_i^{-1}\frac{q_i^2z-a}{z-a}
 =q_i\frac{z-aq_i^{-2}}{z-a}
\]
has symmetric center \(aq_i^{-1}\), where \(q_i=q^{d_i}\).
Thus the original variable \(Y_{i,q^s}\) corresponds to raw root
\(q^{s+d_i}\), and hence to the common Yangian label
\((s+d_i)/2\). This shift is the same at \(q\) and \(q'\).
The resulting identification preserves exactly the integer
labels \(s\) in Section~\ref{sec:notation}.

Exactness preserves the simple bases. The \(q\)-character diagram
preserves multiplication and coefficients. A tensor square has
length one exactly when its Grothendieck class is one simple
basis element, so reality is preserved. Deletion of
monomials with labels \(s>0\) is also preserved.
\end{proof}

It is therefore enough to prove Theorem~\ref{thm:main} at the
transcendental parameter \(q_0\). The right-hand side depends only
on \(C\), integer labels and the fixed potential. From now until
the last step of the proof we work at \(q_0\), using
Lemma~\ref{lem:base-change} when applying formal-parameter results.

\subsection{Seeds and representation-theoretic inputs}

An \emph{ice seed} consists of algebraically independent variables
\(x=(x_u)_{u\in K}\), a subset \(J\subseteq K\) of mutable vertices,
and an extended exchange matrix \(\bb=(b_{uv})_{u\in K,v\in J}\).
The vertices in \(K\setminus J\) are frozen. Our sign convention is
\[
 b_{uv}=\#\{v\longrightarrow u\}-\#\{u\longrightarrow v\}.
\]
Its principal quiver is the full quiver on \(J\). For
\(a\in\Z^K\), set
\[
 x^a=\prod_{u\in K}x_u^{a_u},\qquad
 \yp_v=\prod_{u\in K}x_u^{b_{uv}}\quad(v\in J).
\]
Mutation at \(k\in J\) replaces \(x_k\) and the extended matrix by
\[
 x'_k=x_k^{-1}\left(\prod_{i\in K}x_i^{\pp{b_{ik}}}
                   +\prod_{i\in K}x_i^{\pp{-b_{ik}}}\right),
 \qquad x'_i=x_i\quad(i\ne k),
\]
and, for \(i\in K\), \(j\in J\),
\[
 b'_{ij}=
 \begin{cases}
  -b_{ij},&i=k\text{ or }j=k,\\
  b_{ij}+\pp{b_{ik}}\pp{b_{kj}}
         -\pp{-b_{ik}}\pp{-b_{kj}},&\text{otherwise}.
 \end{cases}
\]
The Laurent polynomial representing a Grothendieck class in the
specified seed is denoted by \(\operatorname{char}(L)\).

Let \(A\) be a finite-dimensional Jacobian algebra on a finite
vertex set \(J\), with indecomposable injectives \(I_v\), \(v\in J\).
A \emph{decorated representation}
\(\mathcal M=(M,V_0)\) consists of a finite-dimensional \(A\)-module
\(M\) and a tuple \(V_0=((V_0)_v)_{v\in J}\) of finite-dimensional
vector spaces. Its \(F\)-polynomial is \(F_M\).
Take the minimal injective copresentation
\[
 0\longrightarrow M\longrightarrow I_M^0
       \xrightarrow{d}I_M^1.
\]
Here \(I_M^0\) is the injective envelope of \(M\),
\(I_M^1\) is the injective envelope of \(I_M^0/M\), and \(d\)
is the quotient map followed by that envelope inclusion.
Form the two-term complex, in degrees \(0,1\),
\begin{equation}\label{eq:Phi}
 \Phi(\mathcal M)=
 (I_M^0\xrightarrow{d}I_M^1)\oplus(0\longrightarrow I_{V_0}),
 \qquad I_{V_0}=\bigoplus_{v\in J}I_v^{\dim(V_0)_v}.
\end{equation}
Write \(\inj A\) for the category of finite-dimensional injective
\(A\)-modules and \(\Kh(\inj A)\) for its bounded homotopy category:
chain maps are identified modulo chain homotopy. We use the
cohomological shift \(X[1]^j=X^{j+1}\), with differential
\(-d_X^{j+1}\). Write \(\Phi(\mathcal M)=(I^0\to I^1)\) and
identify injective classes with their multiplicity vectors on \(J\).
The degree and self \(E\)-invariant are
\begin{equation}\label{eq:g-E}
 g(\mathcal M)=[I^1]-[I^0],\qquad
 E(\mathcal M)=
 \dim\Hom_{\Kh(\inj A)}(\Phi(\mathcal M),\Phi(\mathcal M)[1]).
\end{equation}
These are \cite[(4.3)--(4.4), Appendix A.19--A.20]{CFM}.
In particular, their \(E\) is the self \(E\) preserved in
\cite[Theorem 7.1]{DWZ2}. The kernel of \eqref{eq:Phi} is \(M\).
A two-term complex is \emph{presilting} when its Hom to every
positive shift of itself vanishes. For a complex in degrees
\(0,1\), shifts by at least two have no overlapping nonzero terms,
so this condition is equivalent to \(E=0\).

\begin{theorem}[ADE realization]\label{thm:ADE-input}
Let \(\Delta\) be a simply laced finite Dynkin diagram, choose
bipartite heights \(\xi_i\in\{0,-1\}\) with
\(|\xi_i-\xi_j|=1\) on each edge, and let \(\ell\ge1\) be an integer.
Consider the finite window with spectral labels
\[
 \xi_i-2\ell,\ \xi_i-2\ell+2,\ \ldots,\ \xi_i.
\]
In its standard Hernandez--Leclerc seed, let \(L(m)\) be any real
simple. There is a decorated representation \(\mathcal M=(M,V_0)\)
of the principal Jacobian algebra such that
\begin{equation}\label{eq:ADE-input}
 E(\mathcal M)=0,\qquad
 \operatorname{char}(L(m))=x^{\widetilde g}F_M(\yp).
\end{equation}
The mutable part of \(\widetilde g\) is the injective degree of
\(\mathcal M\); all frozen coordinates are included.
The polynomial \(F_M\) uses ordinary Euler characteristics.
The conclusion holds with frozen tensor factors and decoration.
\end{theorem}

This is the combined output of \cite[Theorem 3.13, Proposition 6.6,
and Corollary 6.7]{Juan}. Theorem 3.13 constructs a two-term
presilting complex, so \eqref{eq:g-E} gives self \(E\)-invariant zero.
Proposition 6.6 identifies the
original deletion truncation and prescribed finite kernel.
Corollary 6.7 restores the frozen factors. The coordinate there
denoted \(s\) for a mutable vertex corresponds to the potential
coordinate \(p=s-1\) here. Appendix~\ref{app:euler} details the
Euler and boundary conventions.

Let \(\mathcal K_t(\g)\) be the quantum Grothendieck ring, with
canonical basis \(L_t(m)\) indexed by dominant monomials.
The parameter \(t\) here is the deformation parameter of this
ring, and is distinct from the quantum-loop parameter \(q\).

\begin{theorem}[Actual simple specialization]\label{thm:actual-input}
For every finite Dynkin type and every dominant monomial \(m\),
\[
 L_t(m)\big|_{t=1}=\chq L(m).
\]
\end{theorem}

We use \cite[Theorem 1.1]{Tang}, with the Laurent generation
calculation of Proposition 12.2 supplied in Appendix~\ref{app:g2}.
The statement concerns the ordinary
finite-dimensional type \(1\) simple with highest monomial \(m\).
The classical cases are also covered by
\cite[Theorem 2.13]{FQ}.

Theorem~\ref{thm:actual-input} changes the canonical-basis
isomorphisms of \cite{FHOO} into actual-simple based-ring
isomorphisms at \(t=1\).

\section{Cofinal finite windows}\label{sec:windows}

\subsection{The standard finite seed}

For integers \(a\le0\), put
\begin{align}
 K_a&=\{(i,p)\in V:a\le p+d_i\le0\},\label{eq:Ka}\\
 J_a&=\{(i,p)\in V:a\le p-d_i<p+d_i\le0\}.\label{eq:Ja}
\end{align}
The rows of the finite standard seed are \(K_a\), and its mutable
columns are \(J_a\). The frozen vertices are \(K_a\setminus J_a\).
Only the principal quiver on \(J_a\) is used to form its Jacobian
algebra, denoted by \(A_a\). Initially the potential may be written
with the orientation signs of \cite{CFM}. Lemma~\ref{lem:signs}
below identifies it with the restriction of \(S^-\).

Write \(\bb_a=(b^a_{uv})_{u\in K_a,v\in J_a}\) for its extended
exchange matrix, and
\[
 \yp_v=\prod_{u\in K_a}x_u^{b^a_{uv}}\quad(v\in J_a).
\]
The standard monomial transformation is
\begin{equation}\label{eq:seed-substitution}
 x_{i,p}\longmapsto z_{i,p+d_i},\qquad
 \yp_{i,p}\longmapsto A_{i,p}^{-1}.
\end{equation}
All variables in the first product \eqref{eq:z} lie within
\([a,0]\) when \((i,p)\in K_a\).

Let \(\cC_{[a,0]}\) be the Serre tensor subcategory whose highest
monomials have labels in this window. The finite cluster algebra
is isomorphic to \(K_0(\cC_{[a,0]})\). We use the convention that
frozen variables are not inverted. For every simple \(L(m)\) in
this category, \cite[Lemma 5.25]{CFM} gives
\begin{equation}\label{eq:CFM-character}
 \operatorname{char}_a(L(m))
 =x^{g^a(m)}P_m(\yp),\qquad
 g^a(m)_{i,p}=u_{i,p+d_i}-u_{i,p-d_i},
\end{equation}
where
\begin{equation}\label{eq:Pm}
 \chqm(L(m))=mP_m(A^{-1}),\qquad P_m(0)=1.
\end{equation}
The polynomial \(P_m\) is supported on \(J_a\); the independence
proved in Section~\ref{sec:notation} makes \eqref{eq:Pm} unique.
The cited lemma applies to every simple and uses the ring
isomorphism of \cite[Theorem 5.1]{HL}.

It is useful to spell out the dependence on \(a\).
The definition of \(\chqm\) deletes only spectral labels above
zero. For a fixed \(L(m)\) it therefore does not change when \(a\)
decreases. Since the \(q\)-character has finitely many monomials,
the polynomial \(P_m\) in \eqref{eq:Pm} has fixed finite support.
All sufficiently deep windows contain that support and the
support of \eqref{eq:original-g}. We regard the same \(P_m\) as
a polynomial in larger sets of mutable variables by giving
the new variables degree zero.

\subsection{Even prefixes and their boundaries}

We choose a cofinal sequence of the windows
\eqref{eq:Ka}--\eqref{eq:Ja} to which the finite isomorphisms of
\cite{FHOO} apply.

\begin{proposition}\label{prop:finite-transport}
There is a strictly decreasing sequence of integers
\((a_n)_{n\ge1}\) tending to \(-\infty\) such that finite mutation
and relabeling give isomorphisms between the standard seed for
\(\cC_{[a_n,0]}\) and bipartite ADE window seeds, with the
following properties.
\begin{enumerate}
\item Every row, including every frozen row, is retained.
\item The nonlocalized finite cluster algebras are isomorphic.
\item At \(t=1\) these isomorphisms preserve the actual simple
      bases and real simples.
\item The extended exchange matrices have full column rank.
\end{enumerate}
\end{proposition}

\begin{proof}
We use the unfolding \((\Delta,\sigma)\) of \cite[\S4.3]{FHOO}.
Here \(\Delta\) is simply laced, \(\sigma\) is a diagram automorphism
of order \(r\), and the original vertex set is
\(I=\Delta_0/\langle\sigma\rangle\). Write
\(\imath\mapsto\bar\imath\) for the orbit projection; then
\(d_i\) is the size of orbit \(i\). The dual Coxeter number of
\(\g\) is denoted by \(h^\vee\). The nonsimply-laced data are
\[
\begin{array}{c|c|c|c}
\text{type of }\g&\Delta&r&h^\vee\\ \hline
B_n&A_{2n-1}&2&2n-1\\
C_n&D_{n+1}&2&n+1\\
F_4&E_6&2&9\\
G_2&D_4&3&4
\end{array}
\]
In type ADE, \(\Delta\) is the original diagram and \(\sigma=\id\).
The automorphisms in the four rows are respectively reflection of
\(A_{2n-1}\), interchange of the two terminal vertices of the fork
of \(D_{n+1}\), the nontrivial automorphism of \(E_6\), and triality
of \(D_4\). These are the conventions of \cite[Table 1]{FHOO}.

For precision, a \(Q\)-datum is a triple \((\Delta,\sigma,\xi)\)
with integer heights satisfying the following conditions.
If adjacent vertices \(\imath,\jmath\) have equal orbit sizes, then
\(|\xi_\imath-\xi_\jmath|=d_{\bar\imath}\).
If adjacent orbits \(i=\{\imath\}\), \(j\) have sizes \(1,r\),
there is a unique \(\jmath\in j\) such that
\[
 |\xi_\imath-\xi_\jmath|=1,\qquad
 \xi_{\sigma^k\jmath}=\xi_\jmath-2k\quad(1\le k<r).
\]
We require \(\xi_\imath\equiv\varepsilon_{\bar\imath}\pmod2\),
where \(\varepsilon_i\) is the parity of the spectral labels of
color \(i\) in the fixed component \(W\).

Choose the height function of \cite[Remark 5.7]{FHOO}, so that
\[
 -2d_{\bar\imath}<\xi_\imath\le0
\]
for each unfolded vertex \(\imath\). The associated infinite
seed is exactly the original seed on \(W^-\).
Let \(w_0\) be the longest Weyl group element of \(\Delta\), let
\(N_\Delta\) be its length, and define \(\imath^*\) by
\(w_0(\alpha_\imath)=-\alpha_{\imath^*}\), where
\(\alpha_\imath\) is the corresponding simple root.
An adapted word successively chooses a vertex whose height is
larger than those of its neighbors and lowers that height by
\(2d_{\bar\imath}\). Take its first \(2nN_\Delta\) positions,
with \(n\ge1\). Denote the height change after one adapted
longest-word block by \(\mathscr D^{-1}\).
Formula (4.7) and Proposition 5.1 of
\cite{FHOO} give
\[
 (\mathscr D^{-1}\xi)_\imath=\xi_{\imath^*}-rh^\vee,\qquad
 \mathscr D^{-2n}\xi=\xi-H_n,\qquad H_n=2nrh^\vee.
\]
Two blocks remove the involution \(\imath\mapsto\imath^*\).

The spectral labels in the prefix are precisely
\[
 \xi_\imath-H_n<s\le\xi_\imath,\qquad
 s\equiv\xi_\imath\pmod{2d_{\bar\imath}}.
\]
Since \(\xi_\imath\) is the largest nonpositive integer in its
residue class and \(H_n\) is divisible by \(2d_{\bar\imath}\),
these are exactly the labels \(-H_n<s\le0\) in that class.
The folding map is a bijection on the union of these classes.
Thus, with
\begin{equation}\label{eq:an}
 a_n=1-H_n,
\end{equation}
the folded rows are exactly \(K_{a_n}\).
The last occurrence of each unfolded color is frozen. A label
\(s\) is such a last occurrence precisely when
\(s-2d_i<a_n\). Its complement is exactly \(J_{a_n}\).
This identifies the frozen boundary point by point.

On the ADE side choose the bipartite heights \(0,-1\).
The same \(2n\) blocks have height span \(2nh_\Delta\), where
\(h_\Delta\) is the Coxeter number, the order of a Coxeter element
of \(\Delta\). In simply laced type this equals the dual Coxeter
number. Each ADE
column has \(nh_\Delta\) positions. Consequently this is the
window of Theorem~\ref{thm:ADE-input} with
\(\ell+1=nh_\Delta\ge2\).

Section 6.2 of \cite{FHOO} constructs the isomorphism for each
finite prefix by commutations and braid moves. In a braid
\(iji\leftrightarrow jij\), the
mutated first position has a later occurrence of its color
within the same block, and hence is mutable. This remains true
in the last block. The finite truncation conditions in
\cite[Lemmas 2.7--2.8 and Remark 2.10]{FHOO} are therefore
satisfied. Sorting by heights or using the adapted-word order
only changes a linear extension by commutations of
nonadjacent colors. The complete matrices transform, so the
frozen rows are retained.

The algebra convention of \cite[Definition A.1]{FHOO} uses
nonnegative powers in cluster monomials and does not invert
the frozen variables. Hence the finite isomorphism identifies
the actual finite Grothendieck subrings. The global isomorphism
preserves the canonical bases by \cite[Theorems 6.1 and 6.3]{FHOO};
Theorem~\ref{thm:actual-input} identifies their specializations
with actual simple bases. If a simple class from the source
window has image \([L']\), that image lies in the finite
target subring. A Serre subcategory has Grothendieck group
freely spanned by its simple classes, a subset of the global
simple basis. Linear independence therefore forces \(L'\)
itself to lie in the target window. If \([L]^2\) is one
simple class, so is \([L']^2\); thus \(L'\) is real.

Finally, \cite[Corollary 1.3]{FHOO} gives a compatible pair
for every finite prefix. The product of the transpose of its
extended exchange matrix with the compatible skew form
has a nonzero diagonal mutable block. The exchange matrix
therefore has full column rank. This property is preserved
by the finite seed transformations.
\end{proof}

\section{Transporting arbitrary decorated representations}\label{sec:mutation}

\subsection{The principal potentials}

The standard principal potentials in the preceding windows are
rigid and Jacobi-finite by \cite[Proposition 6.1]{CFM}.
Here Jacobi-finite means that the completed Jacobian algebra is
finite-dimensional. Rigidity means that every positive-length
cyclic path is, modulo cyclic equivalence, in the Jacobian ideal.
The ordinary and completed Jacobian algebras agree for the
standard potentials. In a finite-dimensional completed Jacobian
algebra the arrow ideal is nilpotent, so its modules are the
nilpotent representations used in the mutation formulas.
We need to identify the potential obtained
after mutation with the standard one at the endpoint.

\begin{lemma}\label{lem:potential-uniqueness}
On a finite loop-free quiver, two rigid Jacobi-finite potentials
are formally right equivalent. The resulting equivalence
preserves the ordinary quiver Grassmannians of finite-dimensional
nilpotent representations, their \(F\)-polynomials, their
injective degrees and their self \(E\)-invariants.
\end{lemma}

\begin{proof}
Let \(\mathfrak m\) be the arrow ideal in the completed path
algebra. Fix a sufficiently high jet order \(N\). The positive-length potentials
modulo cyclic equivalence and \(\mathfrak m^{N+1}\) form a
finite-dimensional affine space. The group of algebra
automorphisms of the truncated path algebra fixing the vertex
idempotents and preserving the arrow ideal is an algebraic
group.

The tangent image of its orbit at a potential \(S\) consists of
cyclic classes of sums
\[
 \sum_a f_a\,\partial_a S,
\]
where \(f_a\) is a path combination with the same endpoints as
\(a\), of positive length. By rigidity every cyclic class is a
sum of classes of \(u(\partial_aS)v\). Cyclic rotation replaces
such a class by that of \(vu(\partial_aS)\). Since \(a\) is not
a loop, an endpoint-compatible coefficient \(vu\) cannot have
length zero. It is therefore an allowed infinitesimal arrow
substitution. The tangent image is the entire space of jets.

Over \(\C\) an algebraic group orbit is smooth and locally
closed. A full-dimensional orbit in this affine space is open.
Both rigid potentials thus have nonempty open jet orbits in
the same irreducible space, and these orbits intersect. Their
jets are right equivalent. A jet automorphism lifts to a
continuous automorphism of the completed path algebra: its
invertible linear part allows the inverse to be solved
successively in the arrow filtration.

Jacobi-finiteness gives \(\mathfrak m^s\) contained in the
Jacobian ideal for some \(s\). The finite determinacy theorem
\cite[Theorem 3.16]{HZ} says that the potential is then
\((s+1)\)-determined. Taking a jet order sufficient for both
potentials turns the jet equivalence into formal right
equivalence.

On a finite-dimensional nilpotent representation all sufficiently
long paths act by zero. Every formal arrow substitution
therefore acts by a finite sum. A family of vertex subspaces
stable under the old arrows is stable under all the new arrows;
the inverse substitution gives the converse. Thus, inside the
same product of ordinary Grassmannians, the two submodule
varieties agree. This argument also holds for families, so
it identifies their scheme structures. The equivalence fixes
the vertex idempotents and is exact. It preserves injective
classes, copresentations and their homotopy spaces, and hence
the degrees and \(E\).
\end{proof}

\begin{lemma}\label{lem:signs}
The signed standard potential and the unsigned potential
\(S^-\), restricted to any finite principal window, are
identified by an arrow rescaling which fixes every vertex.
These rescalings may be chosen simultaneously on \(\Gamma^-\).
\end{lemma}

\begin{proof}
Because the diagram is a tree, choose recursively nonzero
complex numbers \(t_i\) satisfying
\[
 t_i^{-c_{ij}}=-t_j^{-c_{ji}}
\]
on every edge. At each step a nonzero root exists in \(\C\),
and the tree gives no compatibility condition around a cycle.
Multiply every vertical arrow of color \(i\) by \(t_i\).
For the pair of oblique arrows across an edge \(i,j\), choose
their product of scaling factors to be
\(\omega_{ij}/t_i^{-c_{ij}}\), where
\(\omega_{ji}=-\omega_{ij}\) are the signs in the signed
potential. The cycle using vertical arrows of color \(i\)
then receives coefficient \(\omega_{ij}\), and the cycle
using color \(j\) receives coefficient \(-\omega_{ij}\).
The same choice at every height gives the asserted rescaling.
It restricts to every window and does not change any submodule
condition.
\end{proof}

Under reduced mutation, Jacobi-finiteness and rigidity are
preserved by \cite[Corollaries 6.6 and 6.11]{DWZ1}; rigidity
also gives nondegeneracy by \cite[Corollary 8.2]{DWZ1}.
Consequently, along the finite sequences of
Proposition~\ref{prop:finite-transport}, all reduced principal
potentials remain rigid and Jacobi-finite. At the endpoint
Lemma~\ref{lem:potential-uniqueness} identifies the resulting
principal potential with the standard one.

\subsection{Every row of the character}

For \(\mathcal M=(M,V_0)\) and a mutable vertex \(k\), let
\[
 \beta_k:M_k\longrightarrow\bigoplus_{a:k\to j}M_j,
 \qquad x\longmapsto(M_ax)_a,
 \qquad h_k(\mathcal M)=-\dim\ker\beta_k.
\]

\begin{lemma}\label{lem:full-mutation}
Suppose an ice seed has extended matrix \(\bb\). Let
\(\mathcal M\) be a decorated representation of its principal
quiver with potential, and let \(\widetilde g\) be an integral
vector on all rows whose mutable part is its representation
degree. Write
\[
 X=x^{\widetilde g}F_M(\yp),\qquad
 \yp_j=\prod_i x_i^{b_{ij}}.
\]
After mutation at a mutable vertex \(k\), \(X\) has the same
form for the mutated representation and seed. The new degree
on every row is
\begin{equation}\label{eq:full-g-mutation}
 \widetilde g'_k=-\widetilde g_k,\qquad
 \widetilde g'_i
 =\widetilde g_i+\pp{b_{ik}}\widetilde g_k-b_{ik}h
 \quad(i\ne k),
\end{equation}
where \(h=h_k(\mathcal M)\). In particular frozen rows obey
the same formula. The self \(E\)-invariant is unchanged.
\end{lemma}

\begin{proof}
The identities of \cite[Lemma 5.2]{DWZ2} apply to arbitrary
decorated representations. Write \(\mu_k\mathcal M=(M',V'_0)\) and put
\(h'=h_k(\mu_k\mathcal M)\). The coefficient variables mutate by
\[
 y'_k=y_k^{-1},\qquad
 y'_j=y_jy_k^{\pp{b_{kj}}}(1+y_k)^{-b_{kj}}
 \quad(j\ne k).
\]
The cited identities give
\[
 \widetilde g_k=h-h',\qquad
 (1+y_k)^hF_M(y)
 =(1+y_k^{-1})^{h'}F_{M'}(y').
\]
These identities use ordinary Euler characteristics.

Set
\[
 P_+=\prod_i x_i^{\pp{b_{ik}}},\qquad
 P_-=\prod_i x_i^{\pp{-b_{ik}}}.
\]
The exchange relation is \(x_kx'_k=P_++P_-\), and
\(\yp_k=P_+/P_-\). The matrix mutation formula gives
\(\yp'_k=\yp_k^{-1}\) and, for \(j\ne k\),
\begin{align*}
 \yp'_j
 &=\yp_j(P_++P_-)^{-b_{kj}}
              P_+^{\pp{b_{kj}}}P_-^{-\pp{-b_{kj}}}\\
 &=\yp_j\yp_k^{\pp{b_{kj}}}(1+\yp_k)^{-b_{kj}}.
\end{align*}
Indeed, after writing \(P_+=P_-\yp_k\), the exponent of \(P_-\)
is \(-b_{kj}+\pp{b_{kj}}-\pp{-b_{kj}}=0\).
Thus substituting \(y_j=\yp_j\) sends \(y'_j\) to \(\yp'_j\).
Substitution into the \(F\)-identity yields
\begin{align*}
 x^{\widetilde g}F_M(\yp)
 &=x^{\widetilde g}\yp_k^{\,\widetilde g_k-h}
       (1+\yp_k)^{-\widetilde g_k}
       F_{M'}(\yp')\\
 &=(x'_k)^{-\widetilde g_k}
       \prod_{i\ne k}x_i^{\widetilde g_i}
       P_+^{\widetilde g_k-h}P_-^h
       F_{M'}(\yp').
\end{align*}
The exponent contributed to row \(i\ne k\) is
\[
 \pp{b_{ik}}(\widetilde g_k-h)+\pp{-b_{ik}}h
 =\pp{b_{ik}}\widetilde g_k-b_{ik}h.
\]
This proves \eqref{eq:full-g-mutation} for every row. On mutable
rows it is the degree mutation formula of \cite{DWZ2}.
The self \(E\)-invariant is preserved by
\cite[Theorem 7.1]{DWZ2}.
\end{proof}

\subsection{Recovering the original degree}

\begin{lemma}\label{lem:pointed-uniqueness}
Let \(\bb:\Z^J\to\Z^K\) be injective and let
\(g,g_0\in\Z^K\). Suppose \(F,F_0\in\Z[y_j:j\in J]\), both with constant
term \(1\), and
\[
 x^gF(x^{\bb})=x^{g_0}F_0(x^{\bb}).
\]
Then \(g=g_0\) and \(F=F_0\).
\end{lemma}

\begin{proof}
Injectivity ensures that distinct monomials on either side
remain distinct after substitution. In particular, the constant
term on the left contributes \(x^g\) with coefficient \(1\).
It occurs on the right, so \(g=g_0+\bb e\) for some
\(e\in\N^J\). Likewise \(g_0=g+\bb f\) for \(f\in\N^J\).
Thus \(\bb(e+f)=0\), and injectivity gives \(e+f=0\).
Since both are nonnegative, \(e=f=0\). After canceling \(x^g\),
injectivity of the monomial substitution gives \(F=F_0\).
\end{proof}

\begin{proposition}\label{prop:finite-E}
Fix a real simple \(L(m)\in\cC^-\). In each sufficiently deep
window \(a_n\) of Proposition~\ref{prop:finite-transport}, there
is a decorated \(A_{a_n}\)-representation
\(\mathcal M_n=(M_n,V_n)\) such that
\[
 E(\mathcal M_n)=0,\qquad
 g(\mathcal M_n)=g^{a_n}(m)|_{J_{a_n}},\qquad
 F_{M_n}=P_m.
\]
The character with its complete degree is
\(x^{g^{a_n}(m)}P_m(\yp)\).
\end{proposition}

\begin{proof}
Map \([L(m)]\) to the ADE window by
Proposition~\ref{prop:finite-transport}. Its image is a real
simple in that finite category. Apply
Theorem~\ref{thm:ADE-input}, keeping its frozen degree and
decoration. Mutate its representation along the inverse
finite seed sequence. Lemma~\ref{lem:full-mutation} preserves
the complete character and \(E=0\). At the endpoint use
Lemmas~\ref{lem:potential-uniqueness} and \ref{lem:signs} to
regard the result as a representation of \(A_{a_n}\).
These equivalences preserve its ordinary \(F\)-polynomial.

The resulting expression \(x^{\widetilde g}F_{M_n}(\yp)\)
is the same algebra element as \([L(m)]\). On the other hand,
its expression in the original seed is
\eqref{eq:CFM-character}. Both \(F\)-polynomials have constant
term \(1\), and \(\bb_{a_n}\) has full column rank.
Lemma~\ref{lem:pointed-uniqueness} therefore gives
\(\widetilde g=g^{a_n}(m)\) on all rows and \(F_{M_n}=P_m\).
This constructs the representation separately in each sufficiently
deep window. Section~\ref{sec:proof} compares their kernels.
\end{proof}

\section{The prescribed injective presentation}\label{sec:presentations}

We apply the injective complexes \eqref{eq:Phi}--\eqref{eq:g-E}
to identify the prescribed kernel.

\begin{lemma}\label{lem:open-orbit}
Let \(f:I^0\to I^1\) be a minimal two-term complex of injective
\(A\)-modules and suppose
\(\Hom_{\Kh(\inj A)}(f,f[1])=0\). If
\(g=[I^1]-[I^0]\), then
\begin{equation}\label{eq:disjoint}
 I^0=\bigoplus_{v\in J}I_v^{\pp{-g_v}},\qquad
 I^1=\bigoplus_{v\in J}I_v^{\pp{g_v}}.
\end{equation}
The orbit of \(f\) under
\(\Aut_A(I^1)\times\Aut_A(I^0)\) is the unique dense open
orbit of \(\Hom_A(I^0,I^1)\).
\end{lemma}

\begin{proof}
A chain map from \(f\) to \(f[1]\) is determined by a map
\(I^0\to I^1\). Writing the null-homotopies gives
\begin{equation}\label{eq:tangent-quotient}
 \Hom_{\Kh(\inj A)}(f,f[1])
 \simeq
 \frac{\Hom_A(I^0,I^1)}
 {\{af-fb:a\in\End_A(I^1),\ b\in\End_A(I^0)\}}.
\end{equation}
Minimality says that the differential lies in the radical of
the category of finite direct sums of indecomposable injectives.
That radical is a two-sided ideal under composition. If \(I_v\)
occurred in both terms, the map whose corresponding component
is \(\id_{I_v}\) and whose other components vanish would be
nonzero modulo this radical. Every \(af-fb\) is radical, so
this map would give a nonzero class in
\eqref{eq:tangent-quotient}. This contradicts the hypothesis.
The two terms therefore have disjoint indecomposable supports,
which proves \eqref{eq:disjoint}.

The group acts by \((u,v)\cdot f=ufv^{-1}\). Over the dual numbers
\(\C[\epsilon]/(\epsilon^2)\),
\[
 (1+\epsilon a)f(1-\epsilon b)=f+\epsilon(af-fb).
\]
Its differential at the identity is therefore
\((a,b)\mapsto af-fb\). Equation
\eqref{eq:tangent-quotient} says that this differential
surjects onto the tangent space of the affine space
\(\Hom_A(I^0,I^1)\). The orbit is locally closed and has the
full dimension of this space, hence is open. The affine
space is irreducible; two nonempty open orbits would
intersect and therefore be the same orbit. The open orbit
is consequently unique and dense.
\end{proof}

\begin{corollary}\label{cor:finite-kernel}
In each sufficiently deep cofinal window \(a_n\), the
prescribed finite injective terms for the mutable degree
\(g^{a_n}(m)|_{J_{a_n}}\) admit a unique dense open orbit of
differentials. Its kernel \(K_n(m)\) satisfies
\[
 F_{K_n(m)}=P_m .
\]
\end{corollary}

\begin{proof}
The complex \eqref{eq:Phi} of the representation in
Proposition~\ref{prop:finite-E} is minimal, has kernel \(M_n\),
and its Hom to its shift by one vanishes by \eqref{eq:g-E}.
Lemma~\ref{lem:open-orbit} gives exactly the positive and
negative injective terms of the prescribed mutable degree.
Their generic kernel is the module part of that
representation, whose \(F\)-polynomial is \(P_m\).
\end{proof}

\section{Stability with a fixed upper boundary}\label{sec:stability}

We now work with the original unsigned algebra \(A^-\).
By Lemma~\ref{lem:signs}, the algebras \(A_a\) may be
identified with the restrictions of its potential to \(J_a\).
We will prove the fixed-boundary stability needed to pass
from Corollary~\ref{cor:finite-kernel} to the original kernel.

\subsection{A bound for the original paths}

\begin{lemma}\label{lem:path-bound}
Fix vertices \(u=(i,p)\) and \(v=(j,p')\) of \(\Gamma^-\).
There is a bound on the lengths of all paths from \(u\) to
\(v\) which are nonzero in \(A^-\). One possible bound is
\begin{equation}\label{eq:path-bound}
 \operatorname{length}(\pi)
 \le
 \frac{p'-p+(r+2)M(p')}{2},
 \qquad
 M(p')=(r+1)\bigl(-p'+2(r-1)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
A vertical arrow of color \(i\) raises the height by \(2d_i\);
an oblique arrow across \(i,j\) lowers it by \(|b_{ij}|\).
The derivative of the potential with respect to an interior
oblique arrow is a two-term relation. It moves an oblique
arrow \(j\to i\), followed by \(-c_{ij}\) vertical arrows of
color \(i\), to \(-c_{ji}\) vertical arrows of color \(j\),
followed by the same oblique arrow, with a minus sign.
At the upper boundary the missing term gives a zero relation.
These are exactly the relations used in the proof of
\cite[Proposition 4.17]{HL}.

For a nonzero path, apply these relations to move vertical
arrows to the front as far as possible. Termination can be
seen by weighting each vertical arrow by its height rise:
moving a vertical block to the left of an oblique arrow
strictly decreases the sum, over all oblique arrows, of
the vertical rise lying to their right. Each relation
preserves the total vertical rise, the ordered oblique
colors, and the number of oblique arrows.

After removing the initial vertical segment, every maximal
vertical run following an oblique arrow \(j\to i\) has length
strictly less than \(-c_{ij}\). A nonempty run can therefore
occur only at a short vertex \(d_i=1\) next to a multiple
edge. If another vertical run follows after just one
oblique arrow, that next run can again be moved to the
left and merged with the first. Thus the remaining nonempty
runs may be arranged with at least two oblique arrows
between them, as in \cite[Proposition 4.17]{HL}.

Except for a final vertical tail, group each run with the
oblique arrow just before and just after it. These blocks
are disjoint. In lacing \(2\), a run has one vertical
arrow; the entering arrow drops height \(2\), and the
leaving arrow drops at least \(1\). The whole block has
strictly negative height change. In lacing \(3\), the
diagram is \(G_2\); both oblique arrows drop height \(3\),
and the intervening run has at most two vertical arrows,
so the block drops height by at least \(2\). Each such
block has length at most \(r+1\). Other oblique arrows
may be treated as single descending blocks. In the
simply laced case there are only these single-arrow
blocks. The final ungrouped vertical tail has at most
\(r-1\) short vertical arrows and raises height by at
most \(2(r-1)\).

The endpoint of the initial vertical segment has height
at most zero. Since the final endpoint has height \(p'\),
the total descent of the blocks is at most
\(-p'+2(r-1)\). Each block descends by at least one.
If \(O\) is the number of oblique arrows, this gives
\[
 O\le(r+1)\bigl(-p'+2(r-1)\bigr)=M(p').
\]
The moves preserve \(O\), so this bound also holds for the
number of oblique arrows in the original path.

Let \(V_\pi\) be the number of vertical arrows in the
original path. Its original height balance is
\[
 \sum_{\text{vertical arrows}}2d_i
 =p'-p+\sum_{\text{oblique arrows}}|b_{ij}|.
\]
In finite type, \(|b_{ij}|\le r\) for \(i\ne j\).
Therefore
\[
 2V_\pi\le p'-p+rO,\qquad
 V_\pi+O\le\frac{p'-p+(r+2)M(p')}{2}.
\]
If a boundary relation occurred during the rearrangement,
the original path would already be zero. For a nonzero
path all the preceding estimates apply, proving
\eqref{eq:path-bound}.
\end{proof}

\subsection{Corners and injective maps}

For a finite principal set \(J_a\), let \(\mathfrak a_a\)
be the ideal of \(A^-\) generated by the vertex idempotents
outside \(J_a\). The natural finite quotient is
\begin{equation}\label{eq:finite-quotient}
 A^-/\mathfrak a_a\simeq A_a.
\end{equation}
Indeed, for a retained arrow, a cycle not contained in
\(J_a\) contributes a derivative path through a deleted
vertex and hence becomes zero. A derivative with respect
to a deleted arrow has a deleted endpoint. The surviving
relations are exactly the derivatives of the restricted
potential.

\begin{lemma}\label{lem:corners}
For any fixed finite set \(T\subset V^-\), all the maps
\[
 e_uA^-e_v\longrightarrow e_uA_ae_v\qquad(u,v\in T)
\]
are isomorphisms for sufficiently negative \(a\), and they
respect multiplication. These spaces are finite-dimensional.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:path-bound} bounds the lengths of all
nonzero paths between each fixed pair of endpoints.
The quiver is locally finite, so only finitely many
paths of bounded length can start at a fixed vertex.
In particular each fixed corner is finite-dimensional.

For nonempty \(T\), let \(L_T\) be a common nonnegative integer
bound for these path lengths and let \(p_T\) be the least height
of a vertex in \(T\). Choose
\[
 a<p_T-r-2rL_T.
\]
A deleted vertex \((i,p)\in V^-\setminus J_a\) satisfies
\(p-d_i<a\), hence \(p<a+d_i\le a+r\). Each arrow changes
height by at most \(2r\). A path of length at most \(L_T\)
starting in \(T\) therefore has every height at least
\(p_T-2rL_T>a+r\), and cannot meet a deleted vertex.
Every path between vertices of \(T\) through a deleted vertex
is consequently zero in \(A^-\). Such paths span the corner
of \(\mathfrak a_a\), so that ideal has zero intersection
with each of these corners. For empty \(T\) the assertion is vacuous.
Surjectivity follows from \eqref{eq:finite-quotient}.
There are only finitely many pairs in \(T\), so one
bound suffices for all of them. The maps are restrictions
of algebra quotient maps and preserve composition.
\end{proof}

Define the left exact truncation functor
\begin{equation}\label{eq:Ta}
 T_aN=\Hom_{A^-}(A_a,N)
      =\{x\in N:\mathfrak a_ax=0\}.
\end{equation}
The second description is understood in the representation
category with its vertex idempotents. It identifies \(T_aN\)
with the largest subrepresentation supported on \(J_a\).
For \(v\in J_a\), adjunction and
\eqref{eq:injective-adjunction} show that
\[
 T_aI_v=I_v^a,
\]
the injective with socle \(v\) over \(A_a\).

\begin{corollary}\label{cor:Hom-stability}
Fix finite direct sums \(I^0,I^1\) of the injectives \(I_v\).
For all sufficiently negative \(a\), restriction identifies,
compatibly with composition,
\begin{equation}\label{eq:Hom-stability}
 \begin{gathered}
 \End_{A^-}(I^0)\simeq\End_{A_a}(T_aI^0),\qquad
 \End_{A^-}(I^1)\simeq\End_{A_a}(T_aI^1),\\
 \Hom_{A^-}(I^0,I^1)
 \simeq\Hom_{A_a}(T_aI^0,T_aI^1).
 \end{gathered}
\end{equation}
All these spaces are finite-dimensional. The identifications
preserve the change-of-basis actions and their tangent maps.
\end{corollary}

\begin{proof}
For indecomposable terms, the adjunction
\eqref{eq:injective-adjunction} gives
\[
 \Hom_{A^-}(I_u,I_v)
 \simeq\D(I_u)_v
 \simeq e_uA^-e_v.
\]
The last equality uses finite-dimensionality of the corner.
The same formula holds in \(A_a\), and restriction corresponds
to the corner quotient. Apply Lemma~\ref{lem:corners}
to the finite set of socle vertices of \(I^0\oplus I^1\)
and then take the required matrix spaces.
Composition compatibility identifies the endomorphism
algebras, their groups of units, and the maps \(af-fb\).
\end{proof}

\begin{lemma}\label{lem:exhaustion}
Every element of a finite direct sum of the \(I_v\) generates
a finite-dimensional subrepresentation. Consequently, for
every subrepresentation \(N\) of such a sum and every
decreasing cofinal sequence \(a_n\to-\infty\), with
\(a_{n+1}\le a_n\),
\[
 N=\bigcup_n T_{a_n}N .
\]
\end{lemma}

\begin{proof}
First take \(x\in(I_v)_u\). If a path \(\alpha:u\to w\)
acts nontrivially on \(x\), there is a path
\(\beta:w\to v\) such that \(x(\beta\alpha)\ne0\).
The concatenated path is nonzero in \(A^-\).
Lemma~\ref{lem:path-bound}, applied to the fixed endpoints
\(u,v\), therefore bounds the length of \(\alpha\).
Only finitely many paths of this length start at \(u\);
they span the subrepresentation generated by \(x\).
It is finite-dimensional and has finite support.
An arbitrary element has finitely many vertex and direct-sum
components, so the same conclusion holds for it.

Choose \(n\) such that the support of this generated
subrepresentation is in \(J_{a_n}\). Every deleted
idempotent annihilates it, and hence so does the ideal
\(\mathfrak a_{a_n}\). The element is in \(T_{a_n}N\).
As \(n\) increases, the sets \(J_{a_n}\) increase and the
ideals \(\mathfrak a_{a_n}\) decrease. Thus these are
increasing subrepresentations whose union is \(N\).
\end{proof}

\subsection{The top Grassmannian term}

\begin{lemma}\label{lem:degree-dimension}
For every finite-dimensional quiver representation \(X\)
and every vertex \(v\),
\begin{equation}\label{eq:degree-dimension}
 \deg_{y_v}F_X=\dim X_v .
\end{equation}
\end{lemma}

\begin{proof}
Every subrepresentation has dimension at most \(\dim X_v\)
at vertex \(v\), so the left-hand side is no larger than
the right-hand side. The Grassmannian of subrepresentations
of the full dimension vector \(\dim X\) consists only of
\(X\) itself. It is a point. Hence the coefficient of
\(y^{\dim X}\) in \(F_X\) is \(1\), proving the opposite
inequality.
\end{proof}

\section{Proof of the formula}\label{sec:proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
First take the parameter \(q_0\) of
Lemma~\ref{lem:base-change}, and fix a real simple
\(L(m)\in\cC^-\). Let \(I^-=I(m)^-\) and \(I^+=I(m)^+\)
be exactly the injectives in
\eqref{eq:prescribed-injectives}. Choose \(n_0\) so large
that for every \(n\ge n_0\) all the following conditions
hold:
\begin{enumerate}
\item \(L(m)\in\cC_{[a_n,0]}\);
\item every nonzero coordinate of the original degree,
      after the shift \(p=s-d_i\), lies in \(J_{a_n}\);
\item the fixed polynomial \(P_m\) in \eqref{eq:Pm}
      is supported on \(J_{a_n}\);
\item the three isomorphisms \eqref{eq:Hom-stability}
      hold for \(I^-,I^+\).
\end{enumerate}
Each condition holds eventually: the first three concern
finite sets, and the fourth is
Corollary~\ref{cor:Hom-stability}.

By Corollary~\ref{cor:finite-kernel}, for each such \(n\)
there is a differential
\[
 f_n:T_{a_n}I^-\longrightarrow T_{a_n}I^+
\]
with zero tangent cokernel and with
\(F_{\ker f_n}=P_m\). Its terms are the indicated ones:
condition (2) makes the finite mutable degree precisely
the restriction of the original degree, with no omitted
nonzero boundary coordinate.

Fix \(n=n_0\), and lift \(f_{n_0}\) by the Hom isomorphism
to a map
\[
 f:I^-\longrightarrow I^+ .
\]
The two End isomorphisms and their composition compatibility
identify its tangent quotient with the zero quotient
for \(f_{n_0}\). They also show that, for every \(n\ge n_0\),
the restricted map \(T_{a_n}f\) has zero tangent quotient.
Its orbit and the orbit of \(f_n\) are nonempty open orbits
in the same affine space
\(\Hom_{A_{a_n}}(T_{a_n}I^-,T_{a_n}I^+)\).
They coincide by irreducibility. Thus
\begin{equation}\label{eq:fixed-F}
 F_{\ker(T_{a_n}f)}=P_m\qquad(n\ge n_0).
\end{equation}
This establishes compatibility of the independently
constructed finite objects using the unique open orbit.

Put \(K=\ker f\) and \(X_n=T_{a_n}K\).
Left exactness of \(T_{a_n}\) gives
\[
 X_n=\ker(T_{a_n}f).
\]
These are finite-dimensional, since they are submodules
of injectives over the finite-dimensional algebra
\(A_{a_n}\). By Lemma~\ref{lem:exhaustion},
\[
 X_n\subseteq X_{n+1},\qquad K=\bigcup_nX_n.
\]
Regard their dimension vectors and \(F\)-polynomials as
vectors and polynomials on all of \(V^-\), with zero
coordinates outside \(J_{a_n}\). Equations
\eqref{eq:fixed-F} and \eqref{eq:degree-dimension} imply
\[
 \dim(X_n)_v=\deg_{y_v}P_m
 \qquad(v\in V^-,\ n\ge n_0).
\]
The increasing submodules \(X_n\) therefore have exactly
the same finite dimension vector. Each inclusion is
an equality. Their union is the finite-dimensional
module \(K=X_{n_0}\), and \(F_K=P_m\).

The space \(\Hom_{A^-}(I^-,I^+)\) and both endomorphism
algebras are finite-dimensional by
Corollary~\ref{cor:Hom-stability}. The zero tangent
quotient for \(f\) makes its change-of-basis orbit open
in this affine space, by the same argument as in
Lemma~\ref{lem:open-orbit}. It is the unique dense open
orbit. Its kernel is therefore the original generic kernel
\(K(m)\). Using \eqref{eq:Pm} gives
\[
 \chqm(L(m))=mP_m(A^{-1})=mF_{K(m)}(A^{-1}),
\]
which is \eqref{eq:intro}.

Finally let \(q\in\C^\times\) be not a root of unity.
Lemma~\ref{lem:q-independence} sends a real simple with
highest label \(m\) at \(q\) to the real simple with the
same integer label at \(q_0\), and preserves its truncated
character coefficient by coefficient. The quiver, the
potential, the degree, and the two injective terms in
\eqref{eq:prescribed-injectives} depend only on these
integer labels and the Cartan matrix. The same is true
of their generic kernel and its ordinary \(F\)-polynomial.
The identity at \(q_0\) therefore proves the identity
at \(q\), with precisely the original labels and cutoff.
\end{proof}

\appendix

\section{Ordinary Euler characteristics in the ADE input}\label{app:euler}

We give the coefficient and support comparison in the ADE input
\cite[Theorem~3.13 and Corollary~6.7]{Juan}.

\subsection{The coefficient specialization}

Let the Dynkin diagram be simply laced, with vertex set $I$, and choose
integers $\xi_i$ such that $|\xi_i-\xi_j|=1$ when $i\sim j$. Write
$Y_{i,r}=Y_{i,q^r}$ and
\[
 A_{i,r}=Y_{i,r-1}Y_{i,r+1}\prod_{j\sim i}Y_{j,r}^{-1}.
\]
Fix a dominant monomial $m=\prod_{i,r}Y_{i,r}^{w_{i,r}}$ in a finite
window such that $L(m)$ is real. Choose an orientation $Q$ of the
Dynkin diagram and let $\overline Q$ be its double, obtained by
adjoining a reverse arrow $a^*$ to each $a\in Q_1$.
The preprojective algebra is
\[
 \Pi=\mathbb C\overline Q\big/
 \left(e_i\sum_{a\in Q_1}(aa^*-a^*a)e_i:i\in I\right).
\]
Give every arrow degree $-1$ and put $B=\Pi[u]$, where $u$ is
central of degree $2$, as in \cite[Section~4]{Juan}.
The symbols $\operatorname{Hom}_B^0$ and
$\operatorname{Ext}_B^{1,0}$ refer to maps and extensions in the
category of graded $B$-modules with degree-preserving maps. Set
\[
 J_i=\operatorname{Hom}_{\mathbb C}(e_i\Pi,\mathbb C),\qquad
 P_w=\bigoplus_{i,r}J_i\langle r+2\rangle^{w_{i,r}}.
\]
The socle of $J_i$ has degree zero, and $\langle a\rangle$ raises
degrees by $a$. The full kernel supplied by the realization is a rigid
graded module $K=(P_w,U)$, where $U$ is the action of $u$ and
$\operatorname{Ext}^{1,0}_B(K,K)=0$.

For a finitely supported dimension vector $e=(e_{i,s})$,
$\operatorname{Gr}_B(e,K)$ denotes the variety of graded
$B$-submodules of $K$ with that dimension vector.
Juan constructs a smooth graded quiver
variety $X_e$, a regular function $f_e$ on it, and an identification
\[
 Z_e=\operatorname{Gr}_B(e,K)
\]
with a proper invariant union of critical components of $f_e$.
These assertions, including isolation of this union, are
\cite[Lemma~5.1 and Proposition~5.3]{Juan}. Moreover, the cut grading
and the inverse framing cocharacter give an algebraic
$\mathbb C^*$-action satisfying
$f_e(z\cdot x)=z f_e(x)$; see
\cite[Lemma~5.4 and equation~(5.11)]{Juan}.
For nonempty $X_e$, put $D_e=\dim_{\mathbb C}X_e$ and
\begin{equation}\label{eq:app-critical-polynomial}
 H_e=R\Gamma\bigl(Z_e,\phi_{f_e}[-1]\mathbb Q_{X_e}[D_e]\bigr),
 \qquad
 P_e(t)=\sum_j t^{-j}\dim_{\mathbb Q}H^j(H_e).
\end{equation}
Empty varieties contribute zero. Here $\phi[-1]$ is the
perverse-normalized vanishing-cycle functor, as in
\cite[equation~(5.12)]{Juan}.

Theorem~6.3 of \cite{Juan} identifies, before either specialization,
\begin{equation}\label{eq:app-zero-coefficient}
 P_e(t)=a_{e,0}(t),
\end{equation}
where $a_{e,0}(t)$ is the zero-stratum multiplicity in Nakajima's
proper-map decomposition. By \cite[equation~(3.18)]{Nakajima},
$a_{e,0}(1)$ is the coefficient of
$m\prod_{i,s}A_{i,s-1}^{-e_{i,s}}$ in the character of the actual
simple $L(m)$. The cohomological variable $t$ is independent of the
loop parameter $q$. Juan writes $t=v^2$ in the quantum character;
specializing $v=1$ gives $t=1$.

\begin{proposition}\label{prop:app-euler}
With these conventions,
\begin{equation}\label{eq:app-euler-coefficient}
 a_{e,0}(1)=\chi\bigl(\operatorname{Gr}_B(e,K)\bigr).
\end{equation}
Consequently,
\begin{equation}\label{eq:app-full-character}
 \chi_q(L(m))
 =m\sum_e\chi\bigl(\operatorname{Gr}_B(e,K)\bigr)
                  \prod_{i,s}A_{i,s-1}^{-e_{i,s}}.
\end{equation}
\end{proposition}

\begin{proof}
The precise vanishing-cycle input is \cite[Lemma~6.4]{Juan}:
if $X$ is smooth of pure dimension $D$, $f(z\cdot x)=zf(x)$,
and $Z\subset f^{-1}(0)$ is a proper invariant union of critical
components, then
\[
 \chi\bigl(Z,\phi_f[-1]\mathbb Q_X[D]\bigr)=(-1)^D\chi(Z).
\]
We apply this cited lemma to $(X_e,f_e,Z_e)$. Since
$(-1)^{-j}=(-1)^j$, definition \eqref{eq:app-critical-polynomial}
gives
\begin{equation}\label{eq:app-minus-one}
 P_e(-1)=(-1)^{D_e}\chi(Z_e).
\end{equation}
On the other hand, the parity statement for the zero-stratum
coefficient is
\begin{equation}\label{eq:app-parity}
 a_{e,0}(t)\in t^{D_e}\mathbb Z_{\geq0}[t^{-2}]
 \qquad\text{\cite[equation~(3.18) and Remark~3.20]{Nakajima}}.
\end{equation}
Every exponent in this polynomial is congruent to $D_e$ modulo two.
Thus \eqref{eq:app-zero-coefficient} implies
$P_e(-1)=(-1)^{D_e}P_e(1)$. Comparing with
\eqref{eq:app-minus-one} cancels the sign and proves
\eqref{eq:app-euler-coefficient}. Distinct finite dimension vectors
give distinct monomials: at the largest spectral index where their
difference is nonzero, the exponent of $Y_{i,s}$ in their ratio is
the negative of that nonzero entry. The coefficient dictionary
therefore gives \eqref{eq:app-full-character}.
\end{proof}

This is the specialization in \cite[Theorem~6.5]{Juan}.

\subsection{The prescribed finite kernel}

Fix $\ell\geq1$ and write the highest-monomial window and the mutable
window as
\begin{align*}
 \mathcal Y_{\ell,\xi}
   &=\{(i,r):\xi_i-2\ell\leq r\leq\xi_i,
                         \ r\equiv\xi_i\pmod2\},\\
 W_{\ell,\xi}
   &=\{(i,s):\xi_i-2\ell+2\leq s\leq\xi_i,
                         \ s\equiv\xi_i\pmod2\}.
\end{align*}
Assume that $w$ is supported on $\mathcal Y_{\ell,\xi}$.
Let $\chi_q^{\leq\xi}$ delete each monomial containing a variable
$Y_{i,s}$ with $s>\xi_i$ to a nonzero power. The lower-support
calculation below identifies this with deletion outside the full
highest-monomial window $\mathcal Y_{\ell,\xi}$.
Extend $w$ by zero and put
$g^{\mathrm{full}}_{i,s}=w_{i,s}-w_{i,s-2}$. The full reduced
injective presentation in \cite[Proposition~4.3]{Juan} has the terms
\begin{equation}\label{eq:app-full-presentation}
 I_- =\bigoplus_{i,s}\mathbb I(i,s)^{[-g^{\mathrm{full}}_{i,s}]_+},
 \qquad
 I_+ =\bigoplus_{i,s}\mathbb I(i,s)^{[g^{\mathrm{full}}_{i,s}]_+},
\end{equation}
where $\mathbb I(i,s)$ is the graded injective with socle at $(i,s)$.
The module $K$ is the kernel of a map in the open orbit of
$\operatorname{Hom}_B^0(I_-,I_+)$.

The graded cover of $B$ has vertices $(i,s)\in I\times\mathbb Z$;
its morphisms from $(i,s)$ to $(j,t)$ are $e_jB_{t-s}e_i$.
Graded $B$-modules are representations of this category.
For a finite set $S\subset I\times\mathbb Z$, let $B_S$ be its
quotient by the vertex idempotents outside $S$, and let
$\Gamma_SN$ be the largest submodule of $N$ supported on $S$.
For $(i,s)\in S$, write $\mathbb I_S(i,s)$ for the indecomposable
injective $B_S$-module with socle at $(i,s)$.
Lemma~4.4 of \cite{Juan} gives
\[
 \Gamma_S\mathbb I(i,s)=
 \begin{cases}
  \mathbb I_S(i,s),&(i,s)\in S,\\
  0,&(i,s)\notin S,
 \end{cases}
\]
and identifies the restricted generic kernel with $\Gamma_SK$.
Indeed, $\Gamma_S$ is right adjoint to the exact inclusion of
$B_S$-modules and hence is left exact. The map
\[
 \operatorname{Hom}_B^0(I_-,I_+)
 \longrightarrow
 \operatorname{Hom}_{B_S}(\Gamma_SI_-,\Gamma_SI_+)
\]
is surjective: compose a map on the right with
$\Gamma_SI_+\hookrightarrow I_+$ and extend it from
$\Gamma_SI_-\subset I_-$ by injectivity. This surjective linear map
is open. The image of the ambient open orbit is contained in one
finite change-of-basis orbit, so that orbit is open. Left exactness
identifies its kernel with $\Gamma_SK$. In particular,
\begin{equation}\label{eq:app-specified-kernel}
 K_{\ell,\xi}(m)\simeq\Gamma_{W_{\ell,\xi}}K,
\end{equation}
with precisely the positive and negative injective multiplicities
prescribed by $g^{\mathrm{full}}|_{W_{\ell,\xi}}$.

We also record why the original monomial deletion has exactly this
effect, as in \cite[Proposition~6.6]{Juan}. A nonzero degree-$t$
component of $J_j$ at color $i$ requires
$t\geq\operatorname{dist}(i,j)$, where $\operatorname{dist}(i,j)$
is the distance in the Dynkin diagram. A component of
$J_j\langle r+2\rangle$ occurring in $P_w$ therefore has degree
\[
 s\geq \xi_j-2\ell+2+\operatorname{dist}(i,j)
   \geq\xi_i-2\ell+2.
\]
Thus every coordinate $(i,s)$ in the support of $K$ has
$s\ge\xi_i-2\ell+2$. Its root factor $A_{i,s-1}$ has same-color
indices $s-2,s$ and neighboring indices $s-1$, all at or above
their respective lower highest-monomial bounds. Every term in
\eqref{eq:app-full-character} therefore satisfies the lower cutoff.
Deletion above $\xi$ is exactly deletion outside
$\mathcal Y_{\ell,\xi}$.
If a submodule dimension vector $e$ has $e_{i,s}>0$ with $s>\xi_i$,
choose such a coordinate with maximal $s-\xi_i$, and then with
maximal $\xi_i$. For $j\sim i$, a nonzero $e_{j,s+1}$ would have
either larger excess, when $\xi_j=\xi_i-1$, or the same excess and
larger height, when $\xi_j=\xi_i+1$. Hence all these neighboring
coordinates vanish. The exponent of the out-of-window variable
$Y_{i,s}$ in $m\prod_{j,t}A_{j,t-1}^{-e_{j,t}}$ is consequently
\[
 -e_{i,s}-e_{i,s+2}+\sum_{j\sim i}e_{j,s+1}<0.
\]
The monomial is deleted. Conversely, if $e$ is supported on $W_{\ell,\xi}$,
every factor $A_{i,s-1}$ involved has its same-color indices $s-2,s$
and its neighboring indices $s-1$ in $\mathcal Y_{\ell,\xi}$.
The monomial is retained. Submodules of $K$ supported on $W_{\ell,\xi}$ are
exactly the submodules of $\Gamma_{W_{\ell,\xi}}K$, with the same Grassmannians.
Applying this criterion to \eqref{eq:app-full-character} yields
\[
 \chi_q^{\leq\xi}(L(m))
   =m F_{K_{\ell,\xi}(m)}\bigl(y_{i,s}=A_{i,s-1}^{-1}\bigr),\qquad
 F_{K_{\ell,\xi}(m)}(y)=\sum_e\chi\bigl(\operatorname{Gr}_eK_{\ell,\xi}(m)\bigr)y^e.
\]

\subsection{Finite scope and frozen factors}

The finite enlargement used in \cite[Theorem~6.3]{Juan} can be
chosen once for all $K^{\oplus r}$ with $r$ a positive integer.
Their supports and injective
socle vertices coincide with those of $K$; increasing $r$ changes
only multiplicities. The root factors for $e\leq r\dim K$ likewise
introduce no new spectral positions. One therefore chooses a single
strip containing these positions and places its new frozen row below
the support of $w$.

Finally, the normalization by frozen factors is part of
\cite[Proposition~4.2 and Corollary~6.7]{Juan}. In color $i$ its
multiplicity is $\delta_i=\min_{0\leq k\leq\ell}w_{i,\xi_i-2k}$.
Removing $\delta_i$ full columns gives the unique dominant vector with
the same mutable differences and column minimum zero. Restoring
these columns adds projective-injective full intervals to the rigid
operator and the corresponding frozen tensor factors to $L(m)$.
A full column has zero difference on $W_{\ell,\xi}$, so the prescribed finite
kernel remains $K_{\ell,\xi}(m)$; the highest-monomial prefactor is the original
$m$. Thus the ordinary Euler formula applies with arbitrary frozen
factors. The realization theorem includes every rigid object,
including its decoration, as stated in \cite[Corollary~6.7]{Juan}.

\section{A Laurent normalization in type \texorpdfstring{$G_2$}{G2}}\label{app:g2}

We prove the Laurent unit-ideal identity required in
\cite[Proposition 12.2]{Tang} and \cite[Lemma 4.2.4]{VV}, using
explicit coordinates. The identity is pulled back to the original
variables before it is applied to the current homomorphism.

Throughout this appendix, $q\in\mathbb C^\times$ is not a root of
unity. We number the long vertex by $1$ and the short vertex by $2$,
and use
\[
 C=\begin{pmatrix}2&-1\\-3&2\end{pmatrix},\qquad
 (d_1,d_2)=(3,1),\qquad 2\longrightarrow1.
\]
Fix nonnegative gauge ranks $a_1,a_2$, write
$\Omega=\{(i,r):1\leq r\leq a_i\}$, and put
\[
 R_\Omega=\mathbb C[w_{i,r}^{\pm1}:(i,r)\in\Omega].
\]
This is a Laurent polynomial ring in finitely many independent
variables. A magnetic charge is a tuple
$\gamma=(\gamma_{i,r})\in\mathbb Z^\Omega$.

\subsection{The one-step coefficients}

Let $e_\alpha$ denote the coordinate vector at $\alpha\in\Omega$.
In the abelian multiplication formula of \cite[(3.2.20), (3.2.25)]{VV},
denote the coefficient of the magnetic class $r_\gamma$ in
\[
 r_{\varepsilon e_\alpha}\,r_{\gamma-\varepsilon e_\alpha}
   =c^\varepsilon_\alpha(\gamma)r_\gamma
\]
by $c^\varepsilon_\alpha(\gamma)$, where
$\varepsilon\in\{+1,-1\}$ and $\varepsilon\gamma_\alpha>0$.
The framing contribution is $1$: at the selected coordinate the
two charges $\varepsilon$ and $\gamma_\alpha-\varepsilon$ have the
same weak sign, and at every other coordinate the first charge is
zero. Thus these coefficients have no flavor factor.

Put $\Delta_{rs}=\gamma_{2,r}-3\gamma_{1,s}$.
For the edge $2\to1$, the factor in \cite[(3.2.25)]{VV} is
\[
 1-q^{-3-2b_0}w_{2,r}w_{1,s}^{-1}.
\]
Put $\eta=\varepsilon e_\alpha$. The three integers $b_0,b_1,b_2$
in that formula satisfy
\begin{align*}
 3\eta_{1,s}-\eta_{2,r}&=b_0-b_1,\\
 3(\gamma_{1,s}-\eta_{1,s})-(\gamma_{2,r}-\eta_{2,r})&=b_1-b_2,
\end{align*}
and one of the two conditions
\[
 b_0,b_2\ge0>b_1,
 \qquad\text{or}\qquad b_1\ge0>b_0,b_2.
\]
Adding the two equations gives $b_2=b_0+\Delta_{rs}$.
For $+e_{2,r}$, one has $b_1=b_0+1$. Only the second sign
condition is possible, and it forces $b_0=-1$ and
$\Delta_{rs}\le0$.
For $+e_{1,s}$, one has $b_1=b_0-3$. Only the first condition
is possible, giving $0\le b_0\le2$ and $\Delta_{rs}\ge-b_0$.
For $-e_{2,r}$, one has $b_1=b_0-1$. The first condition gives
$b_0=0$ and $\Delta_{rs}\ge0$; the second is impossible.
For $-e_{1,s}$, one has $b_1=b_0+3$. Only the second condition is
possible, and it gives
$-3\le b_0\le-1$. Writing $b_0=-1-t$ gives
$0\le t\le2$ and $\Delta_{rs}\le t$.
For the long-vertex steps we reverse the quotient using
\[
 1-q^k w_{2,r}w_{1,s}^{-1}
 =-q^k w_{2,r}w_{1,s}^{-1}
       (1-q^{-k}w_{1,s}w_{2,r}^{-1}).
\]
Substitution of the four ranges into these factors gives
the exponents $-1$, $3+2t$, $-3$, and $1-2t$, respectively.
Up to multiplication by Laurent units, the four coefficients are
the following products:
\begin{align}
 P^+_{2,r}
 &=\prod_{s:\,\Delta_{rs}\leq0}
       (1-q^{-1}w_{2,r}w_{1,s}^{-1}),\label{eq:g2-positive-short}\\
 P^+_{1,s}
 &=\prod_{\substack{r,\ 0\leq t\leq2\\\Delta_{rs}\geq-t}}
       (1-q^{3+2t}w_{1,s}w_{2,r}^{-1}),\label{eq:g2-positive-long}\\
 P^-_{2,r}
 &=\prod_{s:\,\Delta_{rs}\geq0}
       (1-q^{-3}w_{2,r}w_{1,s}^{-1}),\label{eq:g2-negative-short}\\
 P^-_{1,s}
 &=\prod_{\substack{r,\ 0\leq t\leq2\\\Delta_{rs}\leq t}}
       (1-q^{1-2t}w_{1,s}w_{2,r}^{-1}).\label{eq:g2-negative-long}
\end{align}
Here $t$ is integral and an empty product is $1$.

For either sign define
\[
 \Gamma_\varepsilon=\{\alpha\in\Omega:
                \varepsilon\gamma_\alpha>0\}.
\]
Every variable in $P^\varepsilon_\alpha$, for
$\alpha\in\Gamma_\varepsilon$, is indexed by
$\Gamma_\varepsilon$. Indeed, for a positive short coordinate,
$\Delta_{rs}\leq0$ implies $\gamma_{1,s}>0$; for a positive long
coordinate, $\Delta_{rs}\geq-t$ implies
$\gamma_{2,r}\geq3\gamma_{1,s}-2\geq1$.
For a negative short coordinate, $\Delta_{rs}\geq0$ implies
$\gamma_{1,s}<0$; for a negative long coordinate,
$\Delta_{rs}\leq t$ implies
$\gamma_{2,r}\leq3\gamma_{1,s}+2\leq-1$.
These inequalities supply the closure needed below, including for
charges with both positive and negative coordinates.

In a factor
$1-q^k w_\alpha w_\beta^{-1}$, the selected coordinate is
$\alpha$, and the zero relation is
\begin{equation}\label{eq:g2-exponent-convention}
 w_\beta=q^k w_\alpha,
 \qquad\text{equivalently}\qquad
 w_\alpha=q^{-k}w_\beta.
\end{equation}
Thus an exponent defined by the latter, current-to-neighbor ratio
is the negative of the factor exponent $k$.
Introduce auxiliary variables only for this Laurent calculation:
\begin{equation}\label{eq:g2-substitution}
 w_{i,r}=q^{s_i}v_{i,r},\qquad s_1=0,\quad s_2=2.
\end{equation}
Under this substitution the factor exponent becomes
$k'=k+s_i-s_j$, when $\alpha=(i,r)$ and $\beta=(j,s)$.
All possibilities are recorded in Table~\ref{tab:g2-exponents};
the inequalities in \eqref{eq:g2-positive-short}--\eqref{eq:g2-negative-long}
may select only a subset of them.

\begin{table}[ht]
\centering
\caption{Factor exponents in the $G_2$ one-step products.}
\label{tab:g2-exponents}
\begin{tabular}{llll}
\toprule
Step & Selected vertex / neighbor & $k$ & $k'$\\
\midrule
Positive & Short / long & $-1$ & $1$\\
Positive & Long / short & $3,5,7$ & $1,3,5$\\
Negative & Short / long & $-3$ & $-1$\\
Negative & Long / short & $-3,-1,1$ & $-5,-3,-1$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The Laurent unit ideal}

\begin{lemma}\label{lem:g2-bezout}
For $\varepsilon\in\{+1,-1\}$ with
$\Gamma_\varepsilon\neq\varnothing$, the polynomials
$P^\varepsilon_\alpha$, $\alpha\in\Gamma_\varepsilon$, generate
the unit ideal of
\[
 R_{\Gamma_\varepsilon}
   =\mathbb C[w_\alpha^{\pm1}:\alpha\in\Gamma_\varepsilon].
\]
This assertion remains valid after tensoring with any commutative
$\mathbb C$-algebra.
\end{lemma}

\begin{proof}
The substitution \eqref{eq:g2-substitution} is an isomorphism from
$R_{\Gamma_\varepsilon}$ to the corresponding Laurent ring in the
$v_\alpha$. Suppose that all the transformed polynomials vanish at
a point of $(\mathbb C^\times)^{\Gamma_\varepsilon}$.
For each $\alpha$ choose a vanishing factor and draw the arrow
$\alpha\longrightarrow\beta$ to its other coordinate.
The preceding inequalities ensure that $\beta\in\Gamma_\varepsilon$.
If a product is empty it cannot vanish, so the choice is possible
at every vertex under the stated supposition.

A finite directed graph in which every vertex has an outgoing
arrow contains a directed cycle. Write such a cycle as
$\alpha_0,\alpha_1,\ldots,\alpha_m=\alpha_0$, with $m>0$,
and write $\alpha_j=(i_j,r_j)$. The selected zero relations give
\[
 v_{\alpha_{j+1}}=q^{k'_j}v_{\alpha_j},\qquad
 q^{E}=1,\qquad E=\sum_{j=0}^{m-1}k'_j.
\]
By Table~\ref{tab:g2-exponents}, every $k'_j$ is strictly positive
when $\varepsilon=+1$ and strictly negative when
$\varepsilon=-1$. Hence $E\neq0$, a contradiction.
Notice also that the change in the cycle sum is zero:
\[
 \sum_{j=0}^{m-1}(s_{i_j}-s_{i_{j+1}})=0.
\]
The substitution therefore preserves the cycle obstruction.

There is no common zero on the algebraic torus. The weak
Nullstellensatz for the finitely generated complex algebra
$R_{\Gamma_\varepsilon}$ implies that the ideal is the whole ring.
Pulling back along \eqref{eq:g2-substitution} gives Laurent
polynomials $b_\alpha$ in the original variables such that
\begin{equation}\label{eq:g2-bezout}
 \sum_{\alpha\in\Gamma_\varepsilon}
        b_\alpha P^\varepsilon_\alpha=1.
\end{equation}
Tensoring this identity with any commutative $\mathbb C$-algebra
preserves the displayed equality.
\end{proof}

The omitted Laurent units can be absorbed in the coefficients
$b_\alpha$. Thus \eqref{eq:g2-bezout} applies to the original
one-step products in the full gauge Laurent ring, tensored with
the flavor ring. If $\gamma\neq0$, use its positive coordinates
when any exist, and otherwise use its negative coordinates.
Equation \eqref{eq:g2-bezout}, with the Laurent units absorbed,
expresses $r_\gamma$ as a sum of gauge-Laurent multiples of
$r_{\varepsilon e_\alpha}r_{\gamma-\varepsilon e_\alpha}$.
Each residual charge has $\sum_\alpha|\gamma_\alpha|$ smaller by one.
Starting from $r_0=1$, induction gives the abelian generation assertion of
\cite[Lemma 4.2.4]{VV}. The flavor-equivariant nil-Hecke and
spherical constructions of \cite[Lemmas 4.2.3 and 4.2.5]{VV}
then use the same identity over the flavor ring and after every
base change of that ring, as required in \cite[\S12.1]{Tang}.
After the identity has been pulled back, all currents, gauge
coordinates, highest monomials, and spectral labels retain their
original definitions.

\subsection{Numerical inversion of the quantum Cartan matrix}

We give the coefficient calculation in \cite[\S12.1]{Tang} for
both $G_2$ and $F_4$. For $F_4$, number the vertices along the chain
with symmetrizer $(2,2,1,1)$, $c_{23}=-1$ and $c_{32}=-2$.
Let $a_i\in\N$, $i\in I$, be the gauge ranks, let
$\ell_i=\sum_jc_{ji}a_j\ge0$ be the framing ranks, and let
$z_{i,t}$, $1\le t\le\ell_i$, be the invertible framing coordinates.
Set
\[
 W_j(u)=\prod_{t=1}^{a_j}(1-w_{j,t}/u),\qquad
 Z_i(u)=\prod_{t=1}^{\ell_i}(1-q_i^2z_{i,t}/u),\qquad
 \delta_j=\prod_{t=1}^{a_j}w_{j,t}.
\]
On the determinant cover introduce units $D_j$ with $D_j^2=\delta_j$.
The geometric Cartan current is
\begin{equation}\label{eq:geometric-cartan-current}
 \Psi_i(u)=\left(\prod_jD_j^{c_{ji}}\right)Z_i(u)
 \frac{\displaystyle\prod_{j\ne i}\prod_{k=1}^{-c_{ji}}
                W_j(q_j^{-c_{ji}-2k}u)}
      {W_i(u)W_i(q_i^{-2}u)}.
\end{equation}
For the paired framings of \cite[\S\S12.1--12.2]{Tang}, the
ordinary current map uses invertible framing coefficients
$\kappa_i$ satisfying
\[
 \kappa_i^2q_i^{2\ell_i-2a_i}
       \prod_{j\ne i}q_j^{-a_jc_{ji}}
       \prod_{t=1}^{\ell_i}z_{i,t}=1.
\]
For a single paired factor, let $\nu$ be its framing color and
$b\in\C^\times$ its spectral multiplier. Its framing ranks are
$\ell_i=2\delta_{i\nu}$, and the two zeros of $Z_\nu$ are
$bq^{s-d_\nu}$ and $bq^{s+d_\nu+H}$. Here $H=12$ for $G_2$
and $H=18$ for $F_4$; $s=1$ for color $1$ of $G_2$ and color $3$
of $F_4$, and $s=0$ in the other four cases.
Each gauge rank in these six factors is even
\cite[\S12.2]{Tang}. Since the zeros of $Z_i$ are $q_i^2z_{i,t}$,
\[
 \prod_{t=1}^{\ell_i}z_{i,t}
 =b^{2\delta_{i\nu}}q^{\delta_{i\nu}(2s+H-4d_i)}.
\]
Thus the normalization units are explicitly
\[
 \kappa_i(b)=b^{-\delta_{i\nu}}
 q^{-\frac12\left(
 d_i(2\ell_i-2a_i)-\sum_{j\ne i}d_j a_jc_{ji}
                  +\delta_{i\nu}(2s+H-4d_i)\right)}.
\]
The exponent of $q$ is integral. Squaring this formula and
multiplying by the preceding framing product verifies the
normalization identity. For products of paired factors, the gauge
and framing ranks add and the units $\kappa_i$ multiply; the same
identity follows by multiplication. These units are Laurent
functions of the spectral multipliers.

The image of the ordinary Cartan current is
$\phi_i(u)=\kappa_i\Psi_i(u)$, and its leading coefficient is
\[
 k_i=\phi_i(\infty)=\kappa_i\prod_jD_j^{c_{ji}}.
\]
Both $k_i$ and $k_i^{-1}$ are images of the ordinary Cartan generators.

For each integer $n>0$ define
\[
 h_{i,n}=n[u^{-n}]\log\frac{\phi_i(u)}{k_iZ_i(u)},\qquad
 p_{j,n}=\sum_{t=1}^{a_j}w_{j,t}^n.
\]
Here $[u^{-n}]$ denotes coefficient extraction in a formal series
at infinity. The argument of the logarithm has constant term one.
The factor $\kappa_i$ cancels, and
\[
 \log W_j(cu)=-\sum_{n>0}\frac{c^{-n}p_{j,n}}n u^{-n}
 \qquad(c\in\mathbb C^\times).
\]
Applying this identity to \eqref{eq:geometric-cartan-current} gives
\begin{equation}\label{eq:cartan-log-coefficients}
 h_{i,n}=(1+q_i^{2n})p_{i,n}
 -\sum_{j\ne i}\sum_{k=1}^{-c_{ji}}
             q_j^{n(c_{ji}+2k)}p_{j,n}.
\end{equation}
Thus the column vectors $h_n=(h_{i,n})_i$ and $p_n=(p_{i,n})_i$
satisfy $h_n=B(q^n)p_n$, where
\begin{equation}\label{eq:g2-quantum-cartan}
 B_{ii}(x)=1+x^{2d_i},\qquad
 B_{ij}(x)=-\sum_{k=1}^{-c_{ji}}x^{d_j(c_{ji}+2k)}\quad(i\ne j).
\end{equation}
For $G_2$ in the numbering above,
\[
 B_{G_2}(x)=
 \begin{pmatrix}
  1+x^6&-x^3-x-x^{-1}\\
  -x^3&1+x^2
 \end{pmatrix}.
\]
Its determinant is
\[
 (1+x^6)(1+x^2)-x^3(x^3+x+x^{-1})
 =1-x^4+x^8=\Phi_{24}(x).
\]
For $F_4$ in this numbering,
\[
 B_{F_4}(x)=
 \begin{pmatrix}
  1+x^4&-x^2&0&0\\
  -x^2&1+x^4&-1-x^2&0\\
  0&-x^2&1+x^2&-x\\
  0&0&-x&1+x^2
 \end{pmatrix}.
\]
Let $\mathfrak d_j$ be its leading principal determinant of order
$j$, with $\mathfrak d_0=1$. Expansion in the last row of each
tridiagonal principal submatrix yields
\begin{align*}
 \mathfrak d_1&=1+x^4,\\
 \mathfrak d_2&=(1+x^4)\mathfrak d_1-x^4\mathfrak d_0
                 =1+x^4+x^8,\\
 \mathfrak d_3&=(1+x^2)\mathfrak d_2-x^2(1+x^2)\mathfrak d_1
                 =1+x^{10},\\
 \mathfrak d_4&=(1+x^2)\mathfrak d_3-x^2\mathfrak d_2
                 =1-x^6+x^{12}=\Phi_{36}(x).
\end{align*}
Here $\Phi_m$ is the $m$th cyclotomic polynomial. At $x=q^n$ these
determinants are nonzero, since $q$ is not a root of unity. Their
inverses are complex scalars, so \eqref{eq:cartan-log-coefficients}
recovers all power sums $p_{j,n}$ from Cartan-current coefficients.

Let $e_{j,k}$ be the elementary symmetric polynomial of degree $k$
in $w_{j,1},\ldots,w_{j,a_j}$. Newton's identities give the explicit
recursion
\[
 e_{j,0}=1,\qquad
 k e_{j,k}=\sum_{n=1}^k(-1)^{n-1}e_{j,k-n}p_{j,n}
 \quad(1\le k\le a_j).
\]
Consequently all coefficients of
\[
 W_j(u)=\sum_{k=0}^{a_j}(-1)^k e_{j,k}u^{-k}
\]
are recovered. Its top elementary symmetric coefficient is
$e_{j,a_j}=\delta_j$.

The inverse determinant coefficients are recovered in the ordinary
gauge Laurent ring from the leading units. Put
\[
 \tau_i=\kappa_i^{-2}k_i^2=\prod_j\delta_j^{c_{ji}}.
\]
The ordinary Cartan matrices have determinant one, and
\[
 (C_{G_2}^{\mathsf T})^{-1}
   =\begin{pmatrix}2&3\\1&2\end{pmatrix},\qquad
 (C_{F_4}^{\mathsf T})^{-1}
   =\begin{pmatrix}
     2&3&4&2\\3&6&8&4\\2&4&6&3\\1&2&3&2
     \end{pmatrix}.
\]
Thus
\begin{equation}\label{eq:gauge-determinant-recovery}
 \delta_i=\prod_j\tau_j^{((C^{\mathsf T})^{-1})_{ij}}.
\end{equation}
The same formula with all exponents negated recovers $\delta_i^{-1}$.
The elementary symmetric coefficients together with $\delta_i^{-1}$
generate the symmetric Laurent polynomials in the gauge variables.
On the determinant cover the unsquared leading units also give
\[
 D_i=\prod_j(\kappa_j^{-1}k_j)^{((C^{\mathsf T})^{-1})_{ij}},
\]
and the negative exponents recover $D_i^{-1}$. This proves the
coefficient-generation statement there as well.

The formal inverse of $Z_i(u)$ has coefficients polynomial in the
framing coordinates, because $Z_i(\infty)=1$. All other divisions
above are by nonzero complex scalars, integers, or the displayed
units. The calculation therefore takes place over the prescribed
flavor ring and persists after each of its base changes, together
with the identity of Lemma~\ref{lem:g2-bezout}.

\end{document}